\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage[margin=27mm,top=25mm,bottom=27mm]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{tikz-cd}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\usepackage{needspace}
\hypersetup{pdftitle={Units in the Ring of Values of Siegel E-Functions in the Broad Sense},
  pdfauthor={David LaPierre, Niklas Fraccaro},
  pdfsubject={A proof by normalized tensor comparison and Kummer coverings},
  pdfkeywords={E-functions, units, differential modules, Tannakian categories, torsors}}
\newcommand{\kk}{\overline{\mathbb Q}}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\Ew}{\mathscr E_{\mathrm w}}
\newcommand{\valE}{\mathbf E_{\mathrm w}}
\newcommand{\Cat}{\mathcal C}
\newcommand{\Gm}{\mathbb G_m}

\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\spmap}{sp}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[1]
\title{Units in the Ring of Values of Siegel E-Functions in the Broad Sense}
\author{David LaPierre, Niklas Fraccaro}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine the units in the ring of values at algebraic points of Siegel $E$-functions in the broad sense. They are precisely the numbers $\alpha e^\beta$ with $\alpha\in\overline{\mathbb{Q}}^\times$ and $\beta\in\overline{\mathbb{Q}}$. Starting from an inverse relation between two values, we use division by an algebraic zero to obtain a relation in the fibre of a finite differential module. A common tensor comparison preserves this relation and, after a finite Kummer covering, can be chosen globally over $\overline{\mathbb{Q}}$ and normalized at the evaluation point. Its analytic realization produces two reciprocal functions with algebraic Laurent coefficients and controlled growth. We then prove directly that such a function is an algebraic constant times an integral power of the variable times the exponential of a polynomial with algebraic coefficients. Evaluation at the normalized point gives the unit classification. The proof applies directly to the broad class; the corresponding statement for the strict class follows as a corollary.
\end{abstract}


\section*{Introduction}
\pdfbookmark[1]{Introduction}{introduction}

Let $\kk$ be a fixed algebraic closure of $\QQ$ in $\CC$, and let $\Ew$
denote the class of Siegel $E$-functions in the broad sense. These are
differentially finite series
\[
 F(z)=\sum_{n\geq0}a_n\frac{z^n}{n!}
\]
whose algebraic coefficients satisfy subfactorial bounds for all their
conjugates and for their common denominators. The precise conditions are
given in Definition~\ref{def:broad-E}. The class is closed under addition,
multiplication and algebraic changes of scale. Consequently, its values at
algebraic points form a ring, which we write as
\[
 \valE=\{F(1):F\in\Ew\}.
\]
Using the point $1$ entails no restriction: if $a\in\kk$, then $F(a)$ is
the value at $1$ of the function $z\mapsto F(az)$.

The question is which nonzero values have a reciprocal in the same ring.
A value belongs to $\valE^\times$ precisely when it is nonzero and its
reciprocal is also the value of a function in the same class. The functions
$\alpha e^{\beta z}$ and $\alpha^{-1}e^{-\beta z}$ already show that
\[
 \kk^\times\exp(\kk)\subseteq\valE^\times.
\]
Our main result proves the reverse inclusion.

\begin{theorem}\label{thm:main}
The group of units of $\valE$ is
\[
 \valE^\times=\kk^\times\exp(\kk)
   =\{\alpha e^\beta:\alpha\in\kk^\times,\ \beta\in\kk\}.
\]
Equivalently, if $f,g\in\Ew$ satisfy $f(1)g(1)=1$, then there exist
$\alpha\in\kk^\times$ and $\beta\in\kk$ such that $f(1)=\alpha e^\beta$.
\end{theorem}

For $E$-functions in the strict sense, the asserted description is
Conjecture~1.2 of Fischler and Rivoal~\cite{FischlerRivoal}; their
discussion on pp.~3--4 also formulates the broad version. The argument
below starts with the broad class itself. In particular, the strict-class
statement will follow from Theorem~\ref{thm:main}.

The main difficulty is that a relation between values is weaker than a
relation between functions. If $f(1)g(1)=1$, one cannot conclude that
$f(z)g(z)=1$; for example, $f(z)=z$ and $g(z)=1$ satisfy the first equality
but not the second. Thus the given function $f$ need not be nowhere zero,
and studying its logarithmic derivative does not directly address the
unit problem. We instead construct other functions $u$ and $v$ satisfying
\[
 u(t)v(t)=1\quad(t\in\CC^\times),\qquad
 u(1)=f(1),\qquad v(1)=g(1).
\]
The construction also controls their poles, their Laurent coefficients at
the origin, and their growth at infinity. These additional properties are
what make the inverse identity useful.

Two arithmetic results of Lepetit~\cite{Lepetit} enter the construction:
division by a nonzero algebraic zero preserves the broad class, and every
broad $E$-function admits an annihilating differential operator with no
finite singularity away from the origin. The algebraic comparison uses
the Tannakian description in Andr\'e~\cite{Andre} and Pianzola's
triviality theorem for torsors on open subsets of the affine
line~\cite{Pianzola}. Each of these inputs is stated in the form used
below, and the passage from them to the required normalized comparison
is proved explicitly.

\par\vspace{\baselineskip}
\noindent\textbf{Formal verification.}

All results and proofs in this paper have been
formalized in Lean 4. The complete formalization
is available at \url{https://github.com/Niklas-Fraccaro/wide-e-values-lean}.

\section*{Outline of the Proof}
\pdfbookmark[1]{Outline of the Proof}{outline}

Choose $f,g\in\Ew$ with $f(1)g(1)=1$. Division by the zero at $1$ gives
another broad $E$-function $h$ such that
\[
 fg-1=(z-1)h.
\]
The suitable differential equations for $f,g,h$ allow us to put these
functions, the constant function $1$, and finitely many derivatives into
a finite free module $M$ over $R=\kk[z,z^{-1}]$ that is stable under
differentiation. The products of elements of $M$ span a second finite
differential module $N$. Multiplication is then a horizontal morphism
$\mu:M\otimes_R M\to N$. Since $h\in N$, the displayed identity becomes
an exact multiplicative relation in the fibre at $z=1$.

We next compare this fibre with the underlying modules. The comparison
has to be chosen simultaneously for every object in the tensor category
generated by $M$, and it must respect the morphism $\mu$ and the unit.
Tannakian theory realizes all such comparisons as a torsor under a linear
algebraic group over $\kk$. To obtain a global comparison, we first pass
to the quotient by the identity component of this group. A connected
component of the resulting finite \emph{\'etale} cover of $\Gm$ is a
Kummer cover $z=t^q$. On this cover, Pianzola's theorem trivializes the
remaining torsor under the connected group. We finally correct the
comparison by a constant tensor automorphism so that its specialization
at $t=1$ is the identity.

Applying this normalized comparison to the fibre classes of $f$ and $g$
produces elements $U,V\in M\otimes_R\kk[t,t^{-1}]$ whose product, computed
in the corresponding base change of $N$, is $1$. Replacing each tensor
$a(z)\otimes p(t)$ by the function $a(t^q)p(t)$ gives the desired
reciprocal functions $u,v$. Their values at $1$ are preserved by the
normalization. Globality of the comparison implies that its coefficients
are Laurent polynomials, so the only possible finite pole is at $0$.
Because the construction is over $\kk$, the Laurent coefficients are
algebraic. The finite-order growth of the original $E$-functions supplies
a common growth bound for $u$ and $v$.

It remains to classify these reciprocal functions. After removing an
integral power $t^m$, we obtain a nowhere-zero entire function $W$ whose
reciprocal is also entire. We construct an entire logarithm normalized
by $W(t)=W(0)e^{L(t)}$ and $L(0)=0$. The two growth bounds control
$\operatorname{Re}L$ on large circles. An explicit Fourier coefficient
calculation then shows that all sufficiently high Taylor coefficients of
$L$ vanish, so $L$ is a polynomial. The Laurent expansion gives
$W(0)\in\kk^\times$, and the formal logarithmic derivative shows that
$L\in\kk[t]$. Thus
\[
 u(t)=\alpha t^m e^{P(t)},\qquad
 \alpha\in\kk^\times,\quad m\in\ZZ,\quad P\in\kk[t],\quad P(0)=0.
\]
Evaluating at $t=1$ gives $f(1)=\alpha e^{P(1)}$, which proves the
required inclusion.

\section{Notation and arithmetic preliminaries}
\label{sec:preliminaries}

Throughout the paper, we fix an algebraic closure
\(\kk\overline{}\) inside \(\CC\).  The chosen inclusion determines
which complex analytic function is associated with a power series over
\(\kk\).  We write
\[
 R=\kk[z,z^{-1}],\qquad \partial=\frac{d}{dz}.
\]
Thus \(R\) is the ring of Laurent polynomials with algebraic coefficients,
equipped with its usual derivation.  When \(K\subset\kk\) is a number
field, its ring of integers is denoted by \(\mathcal O_K\).  All embeddings
of number fields into \(\CC\) are understood to fix \(\QQ\).

\subsection{The broad class of \texorpdfstring{\(E\)}{E}-functions}

We use the following form of the definition of an \(E\)-function in the
broad sense; see \cite[Definition 1 and pp.~1--2 of the arXiv version]{Lepetit}.
The normalization by \(n!\) is part of the definition and will be retained
in every coefficient calculation below.

\begin{definition}
\label{def:broad-E}
A power series
\begin{equation}
 F(z)=\sum_{n=0}^{\infty}a_n\frac{z^n}{n!}
 \label{eq:prelim-series}
\end{equation}
is an \emph{\(E\)-function in the broad sense} if the following conditions
hold.
\begin{enumerate}
 \item All coefficients \(a_n\) belong to one number field \(K\subset\kk\).
 \item The series satisfies a nontrivial homogeneous linear differential
 equation over \(\kk(z)\): there are rational functions
 \(p_0,\ldots,p_r\in\kk(z)\), not all zero, such that
 \[
  \sum_{j=0}^{r}p_j(z)F^{(j)}(z)=0.
 \]
 \item For every \(\varepsilon>0\), there is a constant
 \(C_\varepsilon\geq1\) such that
 \begin{equation}
  |\sigma(a_n)|\leq C_\varepsilon(n!)^\varepsilon
  \qquad(n\geq0,\ \sigma:K\hookrightarrow\CC).
  \label{eq:prelim-conjugates}
 \end{equation}
 \item There are positive integers \(d_n\) satisfying
 \[
  d_na_0,\ldots,d_na_n\in\mathcal O_K
 \]
 and, for every \(\varepsilon>0\), a constant \(C_\varepsilon\geq1\)
 such that
 \begin{equation}
  d_n\leq C_\varepsilon(n!)^\varepsilon\qquad(n\geq0).
  \label{eq:prelim-denominators}
 \end{equation}
\end{enumerate}
We denote this class by \(\Ew\).
\end{definition}

The constants in \eqref{eq:prelim-conjugates} and
\eqref{eq:prelim-denominators} may initially be different; replacing them
by their maximum gives the stated convention.  One may take \(d_n\) to
be the least positive integer clearing \(a_0,\ldots,a_n\).  Such an integer
exists because this is a finite set of algebraic numbers.  This choice
also shows that allowing a separate denominator sequence for each
\(\varepsilon\) gives the same condition: the least clearing integer is
bounded by every admissible choice.

Another common formulation requires the bounds \((n!)^\varepsilon\),
without a multiplicative constant, only for sufficiently large \(n\).
The formulations are equivalent.  Eventual bounds imply the displayed
bounds by increasing the constant to cover the finitely many remaining
indices.  Conversely, apply the displayed bounds with
\(\varepsilon/2\).  Since \((n!)^{\varepsilon/2}\) tends to infinity,
the fixed constant is at most \((n!)^{\varepsilon/2}\) for all sufficiently
large \(n\).  Multiplication gives the eventual bound with exponent
\(\varepsilon\).  The same argument applies to the common denominators.

The particular number field in the definition is immaterial once it
contains all the coefficients.  Indeed, if \(L/K\) is a finite extension,
every embedding \(L\hookrightarrow\CC\) restricts to an embedding of
\(K\), so a bound for all conjugates over \(K\) also bounds those obtained
from \(L\).  Conversely, every embedding of \(K\) into \(\CC\) extends
to \(L\).  Also, an element of \(K\) is integral over \(\ZZ\) if and
only if it belongs to \(\mathcal O_L\); equivalently,
\(\mathcal O_L\cap K=\mathcal O_K\).  Thus the same positive integers
clear the coefficients whether integrality is tested in \(K\) or in
\(L\).  We may consequently enlarge the coefficient field whenever
finitely many additional algebraic numbers occur.

In particular, the rational functions in a chosen differential equation
have only finitely many algebraic coefficients.  Enlarging \(K\) to
include them allows that equation to be written over \(K(z)\), without
changing either arithmetic condition.  This does not assert that one
number field works for every function in the class.  Each function, and
each finite collection used in a given argument, has its own finite
coefficient field.  The bounds on all embeddings are part of the
arithmetic definition; bounding only the fixed complex realization
would give a weaker condition.

For comparison, an \emph{\(E\)-function in the strict sense} satisfies
the same coefficient-field and differential-equation conditions, with
the last two bounds replaced by
\[
 |\sigma(a_n)|\leq C^{n+1},\qquad d_n\leq C^{n+1}
 \qquad(n\geq0)
\]
for a fixed \(C\geq1\).  We shall use the broad definition throughout;
the elementary estimate below explains why every strict \(E\)-function
also belongs to \(\Ew\).

\subsection{Absorption and differential finiteness}

\begin{lemma}
\label{lem:absorption}
Let \(A\geq1\), \(b\geq0\), and \(\eta>0\).  There is a constant
\(C\geq1\) such that
\begin{equation}
 A^n(n+1)^b\leq C(n!)^\eta\qquad(n\geq0).
 \label{eq:prelim-absorption}
\end{equation}
\end{lemma}

\begin{proof}
For \(n\geq2\), at least \(\lfloor n/2\rfloor\) factors in \(n!\)
are at least \(n/2\).  Consequently,
\[
 \log(n!)\geq\lfloor n/2\rfloor\log(n/2).
\]
On the other hand,
\[
 \log\bigl(A^n(n+1)^b\bigr)=n\log A+b\log(n+1).
\]
The ratio of this last expression to
\(\lfloor n/2\rfloor\log(n/2)\) tends to zero.  It is therefore at
most \(\eta\) for all sufficiently large \(n\), which proves
\eqref{eq:prelim-absorption} with \(C=1\) in that range.  Taking the
maximum of \(1\) and the finitely many ratios
\(A^n(n+1)^b/(n!)^\eta\) at the remaining indices completes the proof.
\end{proof}

In particular, a fixed exponential bound is smaller than every positive
factorial power after adjustment of the constant.  Indeed, for each
\(\varepsilon>0\), applying the lemma with \(A=C\), \(b=0\), and
\(\eta=\varepsilon\) gives
\(C^{n+1}\leq C C_\varepsilon(n!)^\varepsilon\).  Applying this to
both the conjugate bounds and the common denominators proves the
inclusion of the strict class in the broad class.  We will also use
Lemma~\ref{lem:absorption} for the polynomial factors introduced by
differentiation.

We next record an algebraic criterion for the differential-equation
condition.  At this stage, power series can be treated formally inside
\(\kk((z))\); their convergence will follow below.

\begin{lemma}
\label{lem:derivative-span}
A formal power series \(F\in\kk[[z]]\) satisfies a nontrivial homogeneous
linear differential equation over \(\kk(z)\) if and only if
\[
 V_F=\operatorname{span}_{\kk(z)}\{F,F',F'',\ldots\}
\]
is finite-dimensional over \(\kk(z)\).
\end{lemma}

\begin{proof}
The assertion is immediate for \(F=0\), so suppose \(F\ne0\).
Choose a differential equation and let \(r\) be the largest index with
nonzero coefficient.  Then \(r\geq1\), since a nonzero rational function
cannot annihilate \(F\) by multiplication.  Dividing by the coefficient
of \(F^{(r)}\) expresses \(F^{(r)}\) as a \(\kk(z)\)-linear combination
of \(F,\ldots,F^{(r-1)}\).  To check stability under differentiation explicitly, if \(W=\operatorname{span}_{\kk(z)}
\{F,\ldots,F^{(r-1)}\}\) and \(w=\sum_{j=0}^{r-1}q_jF^{(j)}\), then
\[
 w'=\sum_{j=0}^{r-1}q_j'F^{(j)}
       +\sum_{j=0}^{r-1}q_jF^{(j+1)}\in W.
\]
All terms except the last possible derivative already lie in the
displayed generating set, and the differential equation deals with
that remaining term.  It follows by induction that every derivative
of \(F\) belongs to \(W\), proving finite-dimensionality.

Conversely, if \(V_F\) has dimension \(s<\infty\), the \(s+1\)
elements \(F,F',\ldots,F^{(s)}\) are linearly dependent over \(\kk(z)\).
Their dependence relation is the required nontrivial homogeneous
differential equation.
\end{proof}

\subsection{Closure properties}

\begin{proposition}
\label{prop:closure}
The class \(\Ew\) contains \(\kk[z]\) and is closed under addition,
multiplication, differentiation, and multiplication by algebraic
constants.  If \(F\in\Ew\) and \(a\in\kk\), then \(F(az)\in\Ew\).
In particular, every derivative of a broad \(E\)-function is again a
broad \(E\)-function.
\end{proposition}

\begin{proof}
Whenever several functions or algebraic constants occur, we replace
their coefficient fields by their finite compositum.  Every embedding
of this compositum restricts to an embedding of each original field,
so the original conjugate bounds remain available.  Algebraic integers
in a smaller number field remain algebraic integers in the compositum.
Thus neither the conjugate bounds nor the common-denominator conditions
are lost by this replacement.

\emph{Differential equations.}
By Lemma~\ref{lem:derivative-span}, the spaces \(V_F\) and \(V_G\)
associated with two functions in \(\Ew\) are finite-dimensional and
stable under differentiation.  The derivatives of \(F+G\) belong to
\(V_F+V_G\).  For products, choose finite spanning sets \(u_i\) of
\(V_F\) and \(v_j\) of \(V_G\).  The space spanned by the finitely
many products \(u_iv_j\) contains \(FG\) and is stable under
differentiation, because
\[
 (u_iv_j)'=u_i'v_j+u_iv_j'.
\]
It therefore contains every derivative of \(FG\).  The derivatives of
\(F'\) already lie in \(V_F\), and scalar multiplication causes no
change to the argument.

For the substitution \(H(z)=F(az)\) with \(a\ne0\), an equation
\(\sum_jp_j(z)F^{(j)}(z)=0\) becomes
\[
 \sum_j a^{-j}p_j(az)H^{(j)}(z)=0.
\]
At least one transformed coefficient is nonzero, so this is a
nontrivial equation over \(\kk(z)\).  When \(a=0\), the function is
the algebraic constant \(F(0)=a_0\), and its derivative vanishes.
This verifies the differential-equation condition for all the claimed
operations.

\emph{Sums and products.}
Write
\[
 F(z)=\sum_{n\geq0}a_n\frac{z^n}{n!},\qquad
 G(z)=\sum_{n\geq0}b_n\frac{z^n}{n!}.
\]
Fix \(\varepsilon>0\), and use the coefficient and denominator bounds
for \(F,G\) with exponent \(\delta=\varepsilon/2\).  The normalized
coefficients of \(FG\) are
\begin{equation}
 c_n=\sum_{j=0}^{n}\binom nj a_jb_{n-j}.
 \label{eq:prelim-product-coefficients}
\end{equation}
For each embedding \(\sigma\), the inequality
\(j!(n-j)!\leq n!\) gives
\[
 \begin{split}
 |\sigma(c_n)|
 &\leq C_FC_G\sum_{j=0}^{n}\binom nj
          (j!)^\delta((n-j)!)^\delta\\
 &\leq C_FC_G\,2^n(n!)^\delta
 \leq C_\varepsilon(n!)^\varepsilon.
 \end{split}
\]
The last inequality is Lemma~\ref{lem:absorption} with
\(A=2\) and \(\eta=\varepsilon/2\).

Let \(d_{F,n}\) and \(d_{G,n}\) clear the respective coefficients
through index \(n\).  Their product clears \(c_0,\ldots,c_n\): for
\(m\leq n\), each term in
\[
 d_{F,n}d_{G,n}c_m
 =\sum_{j=0}^{m}\binom mj
       (d_{F,n}a_j)(d_{G,n}b_{m-j})
\]
is an algebraic integer.  Moreover,
\[
 d_{F,n}d_{G,n}\leq C_FC_G(n!)^{2\delta}
                 =C_FC_G(n!)^\varepsilon.
\]
For \(F+G\), the normalized coefficient is \(a_n+b_n\), whose
conjugates satisfy
\[
 |\sigma(a_n+b_n)|\leq(C_F+C_G)(n!)^\delta.
\]
The same product of denominators clears every coefficient through
index \(n\), since it clears both summands individually.  This proves
both arithmetic conditions for sums and products.

\emph{Derivatives.}
The normalized coefficient sequence of \(F'\) is \(a_{n+1}\).  Using
the bounds for \(F\) with exponent \(\varepsilon/2\), we obtain
\[
 |\sigma(a_{n+1})|
 \leq C_{\varepsilon/2}((n+1)!)^{\varepsilon/2}
 =C_{\varepsilon/2}(n!)^{\varepsilon/2}(n+1)^{\varepsilon/2}
 \leq C_\varepsilon(n!)^\varepsilon.
\]
Here Lemma~\ref{lem:absorption} absorbs the final polynomial factor.
The integer \(d_{F,n+1}\) clears \(a_1,\ldots,a_{n+1}\), and it
obeys precisely the same estimate.  Thus \(F'\in\Ew\); iteration
gives every higher derivative.

\emph{Algebraic constants and changes of variable.}
For \(c\in\kk\), the conjugates of the coefficients \(ca_n\) are
bounded by a fixed multiple of those of \(a_n\).  Choose an integer
\(s\geq1\) such that \(sc\) is integral.  Then \(s d_{F,n}\)
clears the coefficients of \(cF\) through index \(n\), and the fixed
factor \(s\) is absorbed into the constant in the denominator bound.

For \(F(az)\), denote the normalized coefficients by
\(\widetilde a_n=a^na_n\).  Choose \(A\geq1\) bounding the absolute
values of all conjugates of \(a\).  With exponent
\(\varepsilon/2\) in the original bounds,
\[
 |\sigma(\widetilde a_n)|
 \leq C_{\varepsilon/2}A^n(n!)^{\varepsilon/2}
 \leq C_\varepsilon(n!)^\varepsilon.
\]
Choose an integer \(s\geq1\) with \(sa\) integral.  For \(0\leq j\leq n\),
\[
 s^nd_{F,n}\widetilde a_j
   =s^{n-j}(sa)^j(d_{F,n}a_j)
\]
is integral.  Thus \(s^nd_{F,n}\) is a common denominator through
index \(n\), and Lemma~\ref{lem:absorption} gives
\[
 s^nd_{F,n}
 \leq C_{\varepsilon/2}s^n(n!)^{\varepsilon/2}
 \leq C_\varepsilon(n!)^\varepsilon.
\]
For \(a=0\), the algebraic constant already considered gives the
claim directly.

Finally, a polynomial \(\sum_{j=0}^{m}p_jz^j\in\kk[z]\) has normalized
coefficients \(j!p_j\) through index \(m\) and zero coefficients
thereafter.  These coefficients lie in a finite number field, have
bounded conjugates, and admit one fixed common integer denominator.
The polynomial is annihilated by its \((m+1)\)-st derivative.
It therefore belongs to \(\Ew\), completing the proof.
\end{proof}

\subsection{Entire functions and their values}

\begin{lemma}
\label{lem:entire-growth}
Every \(F\in\Ew\) defines an entire function.  There is a constant
\(C_F>0\) such that
\begin{equation}
 |F(z)|\leq C_F\exp(|z|^2)\qquad(z\in\CC).
 \label{eq:prelim-entire-growth}
\end{equation}
The same assertion holds for every derivative of \(F\), with a constant
depending on the derivative.
\end{lemma}

\begin{proof}
Apply \eqref{eq:prelim-conjugates} with \(\varepsilon=1/2\) and the
fixed embedding into \(\CC\).  It gives \(|a_n|\leq C\sqrt{n!}\).
For \(r\geq0\), Cauchy--Schwarz yields
\[
 \begin{split}
 \sum_{n\geq0}\frac{|a_n|r^n}{n!}
 &\leq C\sum_{n\geq0}\frac{r^n}{\sqrt{n!}}\\
 &=C\sum_{n\geq0}\frac{(\sqrt2r)^n}{\sqrt{n!}}\,2^{-n/2}\\
 &\leq C
 \left(\sum_{n\geq0}\frac{(2r^2)^n}{n!}\right)^{1/2}
 \left(\sum_{n\geq0}2^{-n}\right)^{1/2}
 =C\sqrt2\,e^{r^2}.
 \end{split}
\]
The Cauchy--Schwarz inequality may first be applied to the finite sums
through index \(N\).  Its right-hand side is bounded by the two
convergent series displayed above, independently of \(N\).  Letting
\(N\) increase therefore proves convergence of the nonnegative
majorant series; no convergence of the original power series has
been assumed in making this estimate.

For any fixed \(r\), this is a summable majorant on \(|z|\leq r\).
The power series therefore converges uniformly on every closed disc
and defines an entire function.  The same calculation gives
\eqref{eq:prelim-entire-growth} with \(C_F=C\sqrt2\).
Proposition~\ref{prop:closure} places every derivative in \(\Ew\),
so the argument applies to each derivative separately.
\end{proof}

From now on, we identify the formal series with this entire function.
Uniform convergence on compact subsets permits termwise
differentiation, so its normalized coefficients satisfy
\(a_n=F^{(n)}(0)\).  In particular, its ordinary Taylor coefficients
\(a_n/n!\) still lie in the same number field.  A formal differential
identity is also an analytic identity wherever its rational
coefficients are defined: after multiplication by a common
polynomial denominator it becomes an identity between entire
functions with zero Taylor series at the origin, hence holds
everywhere by the identity theorem.  We will use these formal and
analytic descriptions of a function interchangeably.

\begin{proposition}
\label{prop:value-ring}
The set
\begin{equation}
 \valE=\{F(1):F\in\Ew\}
 \label{eq:prelim-value-ring}
\end{equation}
is a \(\kk\)-subalgebra of \(\CC\).  It is also the set of all values
of broad \(E\)-functions at algebraic arguments:
\[
 \valE=\{F(a):F\in\Ew,\ a\in\kk\}.
\]
\end{proposition}

\begin{proof}
All values are defined by Lemma~\ref{lem:entire-growth}.
Proposition~\ref{prop:closure} gives \(F+G,FG,cF\in\Ew\) for
\(F,G\in\Ew\) and \(c\in\kk\); evaluating at \(1\) proves closure
under addition, multiplication, and multiplication by \(\kk\).
The constant functions show that \(\kk\subset\valE\), including
the multiplicative identity.

If \(a\in\kk\), the function \(H(z)=F(az)\) belongs to \(\Ew\)
and satisfies \(H(1)=F(a)\).  Hence every algebraic-argument value
belongs to \(\valE\).  The reverse inclusion follows by taking
\(a=1\).  When \(a=0\), the value is the algebraic coefficient
\(a_0\), consistently with both descriptions.
\end{proof}

The ring property means that a polynomial expression in such values,
with algebraic coefficients, can again be represented by one function at
\(1\).  For example, if \(\xi=F(a)\) and \(\eta=G(b)\), then
\(\xi+\eta=H(1)\) and \(\xi\eta=J(1)\) with
\(H(z)=F(az)+G(bz)\) and \(J(z)=F(az)G(bz)\) in \(\Ew\).
Since \(\valE\) is a subring of \(\CC\), its units are precisely
the nonzero elements whose complex reciprocals also belong to
\(\valE\).  Thus studying \(\valE^{\times}\) amounts to studying
pairs \(f,g\in\Ew\) satisfying \(f(1)g(1)=1\), which is the form
of the problem used in the next section.

\section{Arithmetic input and differential equations}
\label{sec:arithmetic-inputs}

The elementary properties proved above give analytic continuation and
growth, but two further facts are needed to pass from a relation between
values to a finite differential module over $R$. We record the precise
arithmetic results that provide them.

\subsection{Division by an algebraic zero}

\begin{theorem}[Lepetit]\label{thm:division}
Let $F\in\Ew$, let $a\in\kk^\times$, and suppose that $F(a)=0$.
Then the function
\[
 H(z)=\frac{F(z)}{z-a},
\]
with its holomorphic continuation at $a$, belongs to $\Ew$.
\end{theorem}

This is Proposition~18 of~\cite{Lepetit}, on p.~47 of the arXiv version
and pp.~143--144 of the published version. The theorem applies to the
subfactorial coefficient and denominator conditions of
Definition~\ref{def:broad-E}.

The analytic continuation in the statement is easy to describe. A Taylor
expansion at $a$ gives
\[
 F(z)=F'(a)(z-a)+\frac{F''(a)}{2!}(z-a)^2+\cdots,
\]
so $H(a)=F'(a)$ and the quotient is entire. This argument alone does not
establish the arithmetic estimates in Definition~\ref{def:broad-E}.
Their preservation is the content of the cited theorem. In the application
below, it ensures that the quotient can itself be included among the
functions to which the differential-operator result applies.

\subsection{An annihilator with Laurent-polynomial coefficients}

\begin{proposition}[Consequence of Lepetit's structure theorem]
\label{prop:laurent-equation}
For every nonzero $F\in\Ew$, there are an integer $r\geq1$ and
$b_0,\ldots,b_{r-1}\in R$ such that
\begin{equation}\label{eq:arith-laurent-equation}
 F^{(r)}(z)=\sum_{j=0}^{r-1}b_j(z)F^{(j)}(z).
\end{equation}
Thus a finite list of derivatives of $F$ spans an $R$-module stable under
differentiation.
\end{proposition}

\begin{proof}
Proposition~16 of~\cite{Lepetit} supplies a nonzero annihilating
$E$-operator in the broad sense. Theorem~7(a) of the same paper states
that such an operator has no singularities on $\Gm$. These are on
pp.~37 and~39 of the arXiv version, respectively, and pp.~130 and~133 of
the published version.

Write the resulting scalar operator as
\[
 L=a_r(z)\partial^r+a_{r-1}(z)\partial^{r-1}+\cdots+a_0(z),
 \qquad a_r\ne0,
\]
where $\partial=\dd/\dd z$ and the coefficients lie in $\kk(z)$.
Its order cannot be zero: a nonzero rational function times the nonzero
function $F$ cannot vanish identically. Hence $r\geq1$.
Dividing the identity $L(F)=0$ by $a_r$ gives
\[
 F^{(r)}=-\sum_{j=0}^{r-1}\frac{a_j}{a_r}F^{(j)}.
\]
At an ordinary point of a scalar differential equation, the coefficients
of its monic form are regular. The absence of singularities on $\Gm$
therefore says precisely that $a_j/a_r$ has no finite pole away from $0$.

To identify the allowed coefficients, take a rational function $p(z)/s(z)$
in reduced form, with $p,s\in\kk[z]$. If it has no pole in $\kk^\times$,
then every root of $s$ is $0$. Since $\kk$ is algebraically closed,
$s(z)=c z^n$ for some $c\in\kk^\times$ and $n\geq0$. Thus
$p/s\in\kk[z,z^{-1}]=R$. Applying this to the monic coefficients and
setting $b_j=-a_j/a_r$ proves~\eqref{eq:arith-laurent-equation}.

Finally, the derivatives of $F,F',\ldots,F^{(r-2)}$ are already in the
listed span, and the derivative of $F^{(r-1)}$ is in that span by
\eqref{eq:arith-laurent-equation}. Since $\partial R\subseteq R$, the
Leibniz rule then proves stability of the whole $R$-module.
\end{proof}

The order in Proposition~\ref{prop:laurent-equation} is allowed to exceed
the order of the minimal differential equation of $F$. This freedom is
used: a minimal scalar operator may have apparent singularities away
from $0$, whereas the suitable annihilator above has monic coefficients
in the specified ring $R$. Working over this ring will later ensure
that a global comparison introduces no additional finite poles.

\section{From an inverse value to a fibre relation}
\label{sec:fibre-relation}

Fix a unit $\xi\in\valE^\times$. By the definition of the ring of values,
there exist $f,g\in\Ew$ such that
\begin{equation}\label{eq:fibre-values}
 f(1)=\xi,\qquad g(1)=\xi^{-1}.
\end{equation}
Both functions are nonzero. By Proposition~\ref{prop:closure},
$fg-1\in\Ew$, and this function vanishes at $1$. Theorem~\ref{thm:division}
therefore gives $h\in\Ew$ with
\begin{equation}\label{eq:fibre-divided-relation}
 fg-1=(z-1)h.
\end{equation}
If $fg=1$ identically, we take $h=0$. We now encode
\eqref{eq:fibre-divided-relation} in finite modules in a way that keeps
both multiplication and differentiation available.

\subsection{A finite module of actual functions}

Let
\[
 \mathcal A_z=\mathcal O(\CC)[z^{-1}].
\]
Here $\mathcal O(\CC)$ is the ring of entire functions. An element of
$\mathcal A_z$ can be written $z^{-b}F(z)$ with $b\geq0$ and $F$ entire;
it is holomorphic on $\CC^\times$ and has at most a pole at $0$.
Conversely, a function with these properties belongs to $\mathcal A_z$,
because multiplication by a sufficiently high power of $z$ removes its
possible pole. In particular, $\mathcal A_z$ is a subring of the field
of meromorphic functions on $\CC$, and is an integral domain.

For each nonzero $F$ in the finite list $f,g,h$, choose an equation
\eqref{eq:arith-laurent-equation}, of order denoted by $r_F$. Define
\begin{equation}\label{eq:fibre-module-M}
 M=R\cdot1+
   \sum_{\substack{F\in\{f,g,h\}\\F\ne0}}
        \sum_{j=0}^{r_F-1}R\cdot F^{(j)}
 \ \subseteq\ \mathcal A_z.
\end{equation}
The notation denotes the span of the displayed functions, with all
relations they actually satisfy. In particular, the listed generators
are not being declared linearly independent.

There are only finitely many generators in~\eqref{eq:fibre-module-M}.
The derivative of $1$ is zero, and the derivative of each listed
$F^{(j)}$ belongs to $M$: for $j<r_F-1$ it is the next generator, and
for $j=r_F-1$ it is given by~\eqref{eq:arith-laurent-equation}.
For a general element $a=\sum_i p_iF_i$ of $M$, the product rule gives
\[
 a'=\sum_i p_i'F_i+\sum_i p_iF_i'\in M,
\]
because $p_i,p_i'\in R$. Hence
\begin{equation}\label{eq:fibre-M-stable}
 \partial M\subseteq M.
\end{equation}

Since $M$ is a submodule of the integral domain $\mathcal A_z$, it is
torsion-free over $R$: if $p\in R\setminus\{0\}$ and $pa=0$, then
$a=0$. The ring $R$ is a principal ideal domain, being a localization of
$\kk[z]$. The structure theorem for finitely generated modules over a
principal ideal domain therefore shows that $M$ is free of finite rank.
The induced derivation obeys the Leibniz rule, so $M$ is a finite
differential module over $R$.

Every generator in~\eqref{eq:fibre-module-M} is a broad $E$-function,
by Proposition~\ref{prop:closure}. Thus the module consists of finite
Laurent-polynomial combinations of functions with algebraic Taylor
coefficients and the growth bound of Lemma~\ref{lem:entire-growth}.
This concrete description will be retained when the modules are later
realized after a change of variable.

\subsection{The module containing the products}

The module $M$ need not be closed under multiplication. To express the
inverse relation without assuming such closure, put
\begin{equation}\label{eq:fibre-module-N}
 N=\operatorname{span}_R\{ab:a,b\in M\}\subseteq\mathcal A_z.
\end{equation}
If $m_1,\ldots,m_s$ generate $M$, then the $s^2$ products $m_im_j$
generate $N$, since
\[
 \left(\sum_i p_im_i\right)\left(\sum_j q_jm_j\right)
   =\sum_{i,j}p_iq_jm_im_j.
\]
Thus $N$ is finitely generated. Also
\[
 (ab)'=a'b+ab'\in N\qquad(a,b\in M),
\]
and differentiation of the coefficients in an $R$-linear combination
shows $\partial N\subseteq N$. As a submodule of $\mathcal A_z$, it is
torsion-free and hence free of finite rank over $R$.

Because $1\in M$, every $a\in M$ equals the product $a\cdot1$, so
\begin{equation}\label{eq:fibre-M-in-N}
 M\subseteq N.
\end{equation}
In particular, $h\in N$. Multiplication and the constant function $1$
give $R$-linear maps
\begin{align}
 \mu:M\otimes_R M&\longrightarrow N,
 &a\otimes b&\longmapsto ab,\label{eq:fibre-multiplication}\\
 \iota:R&\longrightarrow N,
 &p&\longmapsto p\cdot1.\label{eq:fibre-unit}
\end{align}
The map $\mu$ is surjective by the definition of $N$.
These maps commute with the differential structures. For $\mu$, this is
the product rule, where the differential structure on $M\otimes_R M$
sends $a\otimes b$ to $a'\otimes b+a\otimes b'$. For $\iota$, it is
the equality $(p\cdot1)'=p'\cdot1$. Thus both maps are horizontal
morphisms of differential modules.

\subsection{Specialization in the algebraic fibre}

For an $R$-module $A$, define its fibre at $z=1$ by
\begin{equation}\label{eq:fibre-definition}
 A_1=A/(z-1)A=A\otimes_{R,z\mapsto1}\kk.
\end{equation}
We write $\bar a$ for the class of $a\in A$; the ambient module will
always be specified. Specialization of~\eqref{eq:fibre-multiplication}
and~\eqref{eq:fibre-unit} gives
\[
 \mu_1:M_1\otimes_{\kk} M_1\longrightarrow N_1,
 \qquad \iota_1:\kk\longrightarrow N_1.
\]
The standard identification
\[
 (M\otimes_R M)\otimes_R\kk\simeq M_1\otimes_{\kk} M_1
\]
sends $(a\otimes b)\otimes1$ to $\bar a\otimes\bar b$.
In these terms, $\mu_1(\bar a\otimes\bar b)$ is the class of the
actual product $ab$ in $N_1$.

Since $h\in N$, identity~\eqref{eq:fibre-divided-relation} implies
$fg-1\in(z-1)N$. Reducing this identity modulo $(z-1)N$ yields
\begin{equation}\label{eq:fibre-inverse-relation}
 \mu_1(\bar f\otimes\bar g)=\iota_1(1)
 \qquad\text{in }N_1.
\end{equation}
This is a relation in a finite-dimensional $\kk$-vector space with a
specified multiplication morphism. It does not require a ring structure
on $M_1$.

There is also a numerical evaluation map on these fibres, but it plays a
different role. Every element of $M$ and $N$ is holomorphic at $1$, and
evaluation at $1$ vanishes on $(z-1)A$ for $A=M,N$. Hence it induces
the $\kk$-linear map
\begin{equation}\label{eq:fibre-numerical-evaluation}
 \ev_{A,1}:A_1\longrightarrow\CC,
 \qquad\bar a\longmapsto a(1).
\end{equation}
The map is well defined because two representatives differ by a function
$(z-1)b$ holomorphic at $1$. We do not need it to be injective. In
particular, equation~\eqref{eq:fibre-inverse-relation} was deduced from
the identity with the factor $z-1$ in $N$, rather than from the numerical
identity $f(1)g(1)=1$ alone. The numerical evaluation maps will be used
only after the fibre relation has been lifted, to check that the chosen
values are preserved.

\section{Differential modules and fibre functors}\label{sec:modules}

We now place the modules constructed above in a tensor category. The purpose of this step is to compare their fibres at $z=1$ with the modules themselves in a way which preserves both the multiplication map $\mu$ and the map $\iota$ representing the constant function $1$. We first establish the exactness properties needed for this comparison.

A differential module over $R$ is an $R$-module $A$ equipped with a $\kk$-linear map $\nabla_A:A\to A$ satisfying
\begin{equation}\label{eq:mod-leibniz}
\nabla_A(ra)=r'a+r\nabla_A(a)\qquad(r\in R,\ a\in A).
\end{equation}
We call an $R$-linear map $\phi:A\to B$ horizontal if
\begin{equation}\label{eq:mod-horizontal}
\nabla_B\circ\phi=\phi\circ\nabla_A.
\end{equation}
The modules $M$ and $N$ of actual functions carry this structure through ordinary differentiation. Their multiplication map is horizontal because differentiation satisfies the product rule.

The algebraic fibre of $A$ at $1$ is the vector space
\[
A_1=A/(z-1)A=A\otimes_R\kk,
\]
where $R\to\kk$ sends $z$ to $1$. If $\phi$ is $R$-linear, it induces a linear map $\phi_1:A_1\to B_1$. No differentiation operator is imposed on $A_1$: indeed, the ideal $(z-1)$ is not stable under $\partial$. The fibre construction will be used as a functor to vector spaces.

\subsection{Freeness and exactness}

The following elementary property of $R$ prevents torsion from appearing in finite differential modules.

\begin{lemma}\label{lem:simple-ring}
The only ideals $I\subseteq R$ satisfying $\partial I\subseteq I$ are $0$ and $R$. Moreover, the elements of $R$ annihilated by $\partial$ are exactly $\kk$.
\end{lemma}

\begin{proof}
Suppose that $I\ne0$ is stable under differentiation. Multiplying a nonzero Laurent polynomial in $I$ by a suitable power of $z$ gives a nonzero polynomial belonging to $I$, since $z$ is a unit of $R$. Choose a nonzero polynomial $p\in I\cap\kk[z]$ of least degree. If $\deg p>0$, then $p'$ is a nonzero polynomial of smaller degree, because $\kk$ has characteristic zero. The inclusion $p'\in I$ contradicts the choice of $p$. Thus $p$ is a nonzero constant, so $1\in I$ and $I=R$.

For the assertion about constants, write $r=\sum_{j=a}^{b}r_jz^j$. Then
\[
r'=\sum_{j=a}^{b}j r_jz^{j-1}.
\]
The Laurent monomials are linearly independent over $\kk$, and $j\ne0$ is invertible in $\kk$. Hence $r'=0$ implies $r_j=0$ for every $j\ne0$, as required.
\end{proof}

\begin{lemma}\label{lem:free-modules}
Every differential module over $R$ which is finitely generated as an $R$-module is free of finite rank.
\end{lemma}

\begin{proof}
Let $A$ be such a module, and let $T$ be its torsion submodule. We first show that $T$ is stable under $\nabla_A$. If $a\in T$, choose $0\ne r\in R$ with $ra=0$. Differentiating this equality gives
\[
r\nabla_A(a)=-r'a.
\]
Multiplication by $r$ therefore yields $r^2\nabla_A(a)=0$. Since $R$ is a domain, $r^2\ne0$, and consequently $\nabla_A(a)\in T$.

The ring $R$ is noetherian, so $T$ is finitely generated. Its annihilator
\[
J=\operatorname{Ann}_R(T)=\{r\in R:ra=0\text{ for every }a\in T\}
\]
is nonzero. To see this explicitly, choose generators $a_1,\ldots,a_s$ of $T$ and nonzero elements $r_i$ annihilating $a_i$; then $r_1\cdots r_s$ annihilates all of $T$. If $T=0$, there is already nothing to prove.

For $r\in J$ and $a\in T$, the Leibniz rule gives
\[
0=\nabla_A(ra)=r'a+r\nabla_A(a)=r'a,
\]
where the last equality uses $\nabla_A(a)\in T$. Thus $r'\in J$, so $J$ is a nonzero differential ideal. Lemma~\ref{lem:simple-ring} implies $J=R$. In particular $1$ annihilates $T$, and therefore $T=0$.

It remains to pass from torsion-freeness to freeness. The polynomial ring $\kk[z]$ is a principal ideal domain, and its localization $R=\kk[z,z^{-1}]$ is again a principal ideal domain. A finitely generated torsion-free module over a principal ideal domain is free. Applying this result to $A$ proves the lemma.
\end{proof}

The finite-generation hypothesis is used at a specific point: it provides a single nonzero element annihilating the whole torsion submodule. The connection then makes its annihilator a differential ideal. This argument applies equally to modules presented abstractly and to submodules of a ring of functions. Thus it also applies to the kernels and quotients introduced by tensor constructions, even when those objects are no longer realized as concrete functions.

\begin{corollary}\label{cor:exact-fibre}
Kernels, images and cokernels of horizontal maps between finite differential modules are finite free differential modules. Every short exact sequence of finite differential modules remains exact after passage to the fibre at $1$.
\end{corollary}

\begin{proof}
Let $\phi:A\to B$ be horizontal. If $a\in\ker\phi$, then
\[
\phi(\nabla_Aa)=\nabla_B(\phi(a))=0,
\]
so the kernel is stable under differentiation. Similarly, $\nabla_B(\phi(a))=\phi(\nabla_Aa)$ shows that the image is stable. This stability makes the formula
\[
\nabla_{B/\operatorname{im}\phi}(b+\operatorname{im}\phi)
=\nabla_Bb+\operatorname{im}\phi
\]
well defined on the cokernel. Each resulting operator satisfies the Leibniz rule. The modules are finitely generated because $R$ is noetherian, and Lemma~\ref{lem:free-modules} proves their freeness.

Now consider an exact sequence
\[
0\longrightarrow A\longrightarrow B\longrightarrow D\longrightarrow0
\]
of finite differential modules. The module $D$ is free, so its basis vectors can be lifted to $B$. Extending these lifts $R$-linearly gives a splitting of the sequence as $R$-modules. Tensoring the split sequence with $R/(z-1)$ preserves exactness and gives
\[
0\longrightarrow A_1\longrightarrow B_1\longrightarrow D_1\longrightarrow0.
\]
The splitting need not be horizontal; its $R$-linearity is exactly what is required for this argument.
\end{proof}

\subsection{Tensor products, duals and the generated category}

For finite differential modules $A$ and $B$, the connection on the tensor product is
\begin{equation}\label{eq:mod-tensor-connection}
\nabla_{A\otimes B}(a\otimes b)
=\nabla_A(a)\otimes b+a\otimes\nabla_B(b).
\end{equation}
This formula respects the balancing relation $ra\otimes b=a\otimes rb$: applying the Leibniz rule on either side gives the same term $r'a\otimes b$ in addition to the two terms multiplied by $r$. Thus it defines a connection on $A\otimes_R B$.

The dual module $A^\vee=\operatorname{Hom}_R(A,R)$ is equipped with
\begin{equation}\label{eq:mod-dual-connection}
(\nabla_{A^\vee}\ell)(a)
=\partial(\ell(a))-\ell(\nabla_Aa).
\end{equation}
The right-hand side is $R$-linear in $a$: replacing $a$ by $ra$ produces two terms $r'\ell(a)$ which cancel. It also satisfies the Leibniz rule in $\ell$, so this is a differential module. In particular,
\[
\partial(\ell(a))=(\nabla_{A^\vee}\ell)(a)+\ell(\nabla_Aa),
\]
which proves that evaluation $A^\vee\otimes_R A\to R$ is horizontal.

Coevaluation is horizontal as well. If $e_1,\ldots,e_r$ is a basis of $A$, with dual basis $e_1^\vee,\ldots,e_r^\vee$, it sends $1$ to
\[
\sum_{i=1}^{r}e_i\otimes e_i^\vee.
\]
Write $\nabla_Ae_i=\sum_j c_{ji}e_j$. Formula~\eqref{eq:mod-dual-connection} then gives
\[
\nabla_{A^\vee}e_i^\vee=-\sum_j c_{ij}e_j^\vee.
\]
The derivative of the displayed coevaluation tensor is therefore
\[
\sum_{i,j}c_{ji}e_j\otimes e_i^\vee
-\sum_{i,j}c_{ij}e_i\otimes e_j^\vee=0,
\]
after interchanging the two indices in the first sum. These maps give the usual duality for finite free modules, with all its maps horizontal.

Let $\Cat=\langle M\rangle^\otimes$ be the full category whose objects are the differential subquotients of finite direct sums of modules
\begin{equation}\label{eq:mod-tensor-words}
M^{\otimes a}\otimes_R(M^\vee)^{\otimes b},\qquad a,b\ge0.
\end{equation}
The word with $a=b=0$ is the unit object $R$, with its ordinary derivative. Morphisms in $\Cat$ are horizontal $R$-linear maps. Here a differential subquotient of $T$ means a quotient $U/V$ with $V\subseteq U\subseteq T$ stable under the connection.

We record explicitly the closure properties in this definition. A subobject or quotient of a subquotient of $T$ is another subquotient of $T$, by taking inverse images under the quotient map $U\to U/V$. Finite direct sums preserve this description. Consequently kernels and cokernels of morphisms in $\Cat$ remain in $\Cat$. Corollary~\ref{cor:exact-fibre} shows that they agree with the corresponding module kernels and cokernels. Thus $\Cat$ is abelian.

To check closure under tensor products, write $A=U/V$ and $B=U'/V'$, where $U\subseteq T$ and $U'\subseteq T'$ lie in finite sums of the words~\eqref{eq:mod-tensor-words}. All these modules are free, including the relevant quotients. Tensoring their exact sequences therefore gives
\[
A\otimes_R B\simeq
\frac{U\otimes_R U'}{V\otimes_R U'+U\otimes_R V'}.
\]
Moreover, $U\otimes_R U'$ embeds in $T\otimes_R T'$. The latter is a finite direct sum of tensor words, after applying the symmetry which interchanges factors. The displayed quotient is a differential quotient by~\eqref{eq:mod-tensor-connection}. It follows that $A\otimes_R B$ is an object of $\Cat$.

For duals, the exact sequence $0\to U\to T\to T/U\to0$ splits as $R$-modules. Dualizing therefore shows that $U^\vee$ is a quotient of $T^\vee$. Similarly, dualizing $0\to V\to U\to A\to0$ realizes $A^\vee$ as a submodule of $U^\vee$. These maps are horizontal by~\eqref{eq:mod-dual-connection}. Since the dual of a tensor word is again a tensor word, $A^\vee$ is a subquotient of a finite sum of such words and belongs to $\Cat$.

The associativity, unit and symmetry isomorphisms for tensor products are horizontal by the product rule. Evaluation and coevaluation satisfy the usual duality identities, as they do for finite free modules. Hence $\Cat$ is a rigid symmetric $\kk$-linear tensor category. Finally,
\begin{equation}\label{eq:mod-end-unit}
\operatorname{End}_{\Cat}(R)
=\{r\in R:r'=0\}=\kk.
\end{equation}
Indeed, every $R$-linear endomorphism of $R$ is multiplication by its value at $1$, and this multiplication is horizontal precisely when that value has derivative zero.

\subsection{The two fibre functors}

We use the functors
\begin{equation}\label{eq:mod-two-functors}
\omega_1:\Cat\longrightarrow\operatorname{Vect}_{\kk},\quad A\longmapsto A_1,
\qquad
\vartheta:\Cat\longrightarrow\operatorname{Proj}_R,\quad A\longmapsto A.
\end{equation}
Here $\operatorname{Vect}_{\kk}$ denotes finite-dimensional vector spaces, and $\operatorname{Proj}_R$ denotes finite projective $R$-modules. The second functor forgets the connection. All its values are in fact free, but the projective-module notation is convenient for the general comparison theorem.

\begin{lemma}\label{lem:fibre-functors}
Both functors in~\eqref{eq:mod-two-functors} are exact faithful tensor functors. In particular, $\Cat$ is a neutral Tannakian category over $\kk$, with fibre functor $\omega_1$.
\end{lemma}

\begin{proof}
Exactness of $\vartheta$ follows from the description of kernels and cokernels above. Exactness of $\omega_1$ is Corollary~\ref{cor:exact-fibre}. The tensor constraint for $\omega_1$ is the canonical isomorphism
\[
(A\otimes_R B)\otimes_R\kk
\simeq(A\otimes_R\kk)\otimes_{\kk}(B\otimes_R\kk),
\]
and $\omega_1(R)=\kk$. The corresponding statements for $\vartheta$ follow directly from its definition. These identifications are compatible with associativity, symmetry and the unit.

The forgetful functor is faithful because its action on a morphism does not change the underlying map. For $\omega_1$, let $\phi:A\to B$ be a nonzero horizontal map, and put $I=\operatorname{im}\phi$. The module $I$ is free and nonzero, so
\[
\dim_{\kk} I_1=\rk_R I>0.
\]
Applying the exact fibre functor to $A\twoheadrightarrow I$ and $I\hookrightarrow B$ gives a factorization
\[
\phi_1:A_1\twoheadrightarrow I_1\hookrightarrow B_1.
\]
Its first map is surjective and its second is injective. Since the intermediate space is nonzero, $\phi_1$ cannot vanish. This proves faithfulness.

In particular, $\operatorname{Hom}_{\Cat}(A,B)$ injects into the finite-dimensional vector space $\operatorname{Hom}_{\kk}(A_1,B_1)$, so the morphism spaces are finite-dimensional. Together with rigidity, the abelian structure,~\eqref{eq:mod-end-unit}, and the exact faithful functor $\omega_1$, these are the neutral Tannakian properties asserted in the statement.
\end{proof}

Faithfulness concerns horizontal morphisms, rather than arbitrary module maps. For example, multiplication by $z-1$ is a nonzero endomorphism of the underlying module $R$ whose fibre at $1$ is zero. It is not horizontal, since
\[
\partial((z-1)r)=r+(z-1)r',
\]
whereas multiplication by $z-1$ after differentiation gives only $(z-1)r'$. The extra term explains why this map does not contradict Lemma~\ref{lem:fibre-functors}. Likewise, when an object consists of functions, the numerical evaluation map $A_1\to\mathbb C$ is separate from the fibre functor. No assertion that such numerical evaluation is injective has been used.

\section{The torsor of tensor comparisons}\label{sec:comparison}

A basis of $M$ identifies its underlying module with $M_1\otimes_{\kk}R$. An independently chosen basis of $N$ gives a second identification, but the two choices need not respect $\mu$. We therefore consider simultaneous comparisons on the whole category $\Cat$. Their compatibility with morphisms will preserve the multiplication relation, while their tensor compatibility will identify the image of a product with the product of the images.

\subsection{Compatible comparisons}

Let $B$ be a commutative $R$-algebra. A tensor comparison over $B$ is a family of $B$-linear isomorphisms
\begin{equation}\label{eq:comparison-components}
\gamma_A:A_1\otimes_{\kk}B\xrightarrow{\ \sim\ }A\otimes_R B,
\qquad A\in\Cat,
\end{equation}
satisfying the following conditions. For every horizontal morphism $\phi:A\to D$, naturality requires
\begin{equation}\label{eq:comparison-naturality}
(\phi\otimes_R1)\circ\gamma_A
=\gamma_D\circ(\phi_1\otimes_{\kk}1).
\end{equation}
For every pair of objects $A,D$, tensor compatibility requires
\begin{equation}\label{eq:comparison-tensor}
\gamma_{A\otimes_R D}=\gamma_A\otimes_B\gamma_D,
\end{equation}
where the canonical tensor-product identifications are understood. On the unit object we require
\begin{equation}\label{eq:comparison-unit}
\gamma_R=\id_B.
\end{equation}
These conditions also impose compatibility with duality: applying naturality to evaluation and coevaluation determines the component on $A^\vee$ from that on $A$.

The functor assigning these families to $B$ is denoted by
\[
\Isom^\otimes(\omega_1\otimes_{\kk}R,\vartheta).
\]
The notation means that $\omega_1$ is first extended from $\kk$ to $R$, and that both resulting functors are then extended to $B$. Thus the comparison is algebraic in its coefficients; no differential equation is being solved in the coefficient ring $B$.

We use the following Tannakian comparison theorem in the form given by Andr\'e \cite[Theorem~2.2.1 and \S2.3]{Andre}. The relevant discussion occupies pages~8--10 of the cited preprint and explicitly permits the fibre at an ordinary closed point as the neutral fibre functor.

\Needspace{13\baselineskip}
\begin{theorem}[Tannakian comparison]\label{thm:tannaka}
For the category $\Cat$ and the functors above, the group
\[
G=\Aut^\otimes(\omega_1)
\]
is an affine algebraic group over $\kk$, and its action on $\omega_1(M)$ identifies it with a closed subgroup of $\GL(\omega_1(M))$. The comparison functor is represented by an affine $R$-scheme
\begin{equation}\label{eq:comparison-torsor}
\Sigma=\Isom^\otimes(\omega_1\otimes_{\kk}R,\vartheta),
\end{equation}
which is a right torsor under $G_R=G\times_{\kk}\Spec R$ for the faithfully flat topology.
\end{theorem}

All hypotheses have been checked in Section~\ref{sec:modules}. In particular, the use of one tensor generator $M$ gives an algebraic group of finite type. This finite-type assertion is needed when we consider its identity component and its finite component group below.

To describe the role of the tensor generator more concretely, put $W=\omega_1(M)$. A tensor automorphism is determined on every tensor word by its component on $W$: tensor products use tensor powers of this component, and the component on $W^\vee$ is its inverse transpose. Naturality with the canonical inclusions and projections determines the components on direct sums. For a subquotient, naturality then determines the induced restriction and quotient maps. Since every object of $\Cat$ is obtained in this way, restriction to $W$ is faithful.

There are algebraic conditions on a matrix in $\GL(W)$ for these constructions to define a tensor automorphism. For instance, a differential submodule $U\subseteq T$ of a tensor construction determines a subspace $\omega_1(U)\subseteq\omega_1(T)$. The matrix acting on $\omega_1(T)$ must preserve this subspace. In a basis adapted to it, this says that a block of matrix entries is zero. Entries of the induced action on a tensor construction are polynomials in the entries of the original matrix and its inverse determinant. Horizontal maps impose analogous equations through the requirement that the corresponding diagrams commute. The theorem identifies the simultaneous solution of these compatibility conditions with $G$. Although all objects and morphisms occur in the definition, their equations generate an ideal in the noetherian coordinate ring of $\GL(W)$, hence an ideal generated by finitely many equations. The existence of the comparison torsor, including its faithfully flat local triviality, is the additional assertion of Theorem~\ref{thm:tannaka}.

\subsection{The torsor and its sections}

We spell out the part of the torsor description that will be used. If $X=\Spec R$ and $P$ is a right torsor under a group scheme $G_X$, then $P\to X$ is faithfully flat and locally trivial for a faithfully flat covering. Its right action satisfies the isomorphism
\begin{equation}\label{eq:comparison-torsor-identity}
P\times_X G_X\xrightarrow{\ \sim\ }P\times_X P,
\qquad(p,g)\longmapsto(p,p\cdot g).
\end{equation}
This identity is the scheme-theoretic expression of free and transitive action in each fibre. It remains valid after every base change.

For $P=\Sigma$, the action has a concrete meaning. A point $g$ of $G$ is a tensor automorphism with components $g_A$ on the fibres $A_1$. Its action on a comparison is given by precomposition:
\begin{equation}\label{eq:comparison-right-action}
(\gamma\cdot g)_A=\gamma_A\circ g_A,
\end{equation}
after extension of scalars to the coefficient ring. If $\gamma$ and $\gamma'$ are two comparisons over the same ring, their componentwise quotient $\gamma_A^{-1}\circ\gamma_A'$ is a tensor automorphism of the source functor. Hence it supplies the unique $g$ with $\gamma'=\gamma\cdot g$, in agreement with~\eqref{eq:comparison-torsor-identity}.

A global section $s:X\to P$ trivializes a torsor: the map
\[
G_X\longrightarrow P,\qquad g\longmapsto s\cdot g
\]
is an isomorphism by~\eqref{eq:comparison-torsor-identity}. Conversely, a trivialization gives a section by evaluating at the identity of the group. For $\Sigma$, such a section is exactly a family~\eqref{eq:comparison-components} over $R$ satisfying~\eqref{eq:comparison-naturality}--\eqref{eq:comparison-unit}.

This last assertion can be read entirely in terms of matrices for each individual object. Choose an $R$-basis $e_1,\ldots,e_r$ of $A$. Its classes form a $\kk$-basis of $A_1$, and a comparison over $B$ has the form
\[
\gamma_A(\overline e_j\otimes1)
=\sum_{i=1}^{r}c_{ij}(e_i\otimes1),\qquad (c_{ij})\in\GL_r(B).
\]
The inverse comparison has coefficients in the same ring $B$. Thus a section over an affine base gives actual module isomorphisms over its coordinate ring, rather than a family which is only invertible at generic points. Under a change of basis the matrices transform by the usual left and right multiplication, so the maps themselves are intrinsic. Naturality imposes identities between these matrices and the matrices of horizontal morphisms; tensor compatibility imposes the corresponding identities for tensor-product matrices.

Theorem~\ref{thm:tannaka} supplies local sections in the faithfully flat topology. The next section produces a global section after the particular finite covering $z=t^q$. Its coefficients will then lie in $R_q=\kk[t,t^{-1}]$. This control of the coefficient ring is needed later: a comparison defined only over $\kk(t)$ could have a denominator $t-a$ with $a\ne0$, and its analytic realization could consequently acquire a pole at $a$.

The comparisons do not have to be horizontal maps from a trivial connection. For example, let $A=Re$ with $\nabla_A(e)=e$. The module isomorphism $\overline e\otimes1\mapsto e$ identifies $A_1\otimes_{\kk}R$ with $A$, but it does not identify the trivial connection with $\nabla_A$, since the derivatives of these two displayed generators are respectively $0$ and $e$. What is required in~\eqref{eq:comparison-naturality} is compatibility with the horizontal morphisms already present in $\Cat$. This is sufficient to preserve $\mu$ and $\iota$.

\section{A global comparison after a Kummer covering}\label{sec:kummer}

We first treat a torsor under an arbitrary algebraic group over $\kk$. The argument separates its finite component group from its connected identity component. The former is removed by a covering of the punctured line; the latter is handled by the following theorem of Pianzola.

\begin{theorem}[Pianzola]\label{thm:pianzola}
Let $k$ be an algebraically closed field of characteristic zero, let $H$ be a smooth connected linear algebraic group over $k$, and let $Y$ be a nonempty open subscheme of $\mathbb A^1_k$. Every \'etale-locally trivial torsor under the constant group scheme $H\times_kY$ has a global section.
\end{theorem}

This is \cite[Proposition~5(ii)(b)]{Pianzola}, on page~5 of the cited preprint. The statement applies to all smooth connected linear groups, so no reductivity assumption will be needed. The qualification ``constant'' refers to the fact that the group scheme comes by base change from $k$.

\subsection{Finite coverings of the punctured line}

\begin{lemma}\label{lem:kummer}
Let $Y\to\Gm$ be a nonempty connected finite \'etale covering over $\kk$, of degree $q$. There is a coordinate $t$ identifying $Y$ with the punctured line for which the covering is
\begin{equation}\label{eq:kummer-cover}
z=t^q.
\end{equation}
\end{lemma}

\begin{proof}
The curve $Y$ is smooth. Its irreducible components are disjoint: a point where two components met would have a local ring with more than one minimal prime and hence would not be regular. Because there are finitely many components, each is both open and closed. Connectedness therefore implies that $Y$ is integral.

Let $\overline Y$ be the normalization of $\PP^1_{\kk}$ in the function field $\kk(Y)$. Normalization in a finite extension of the function field of a smooth curve is finite. In dimension one a normal curve is regular; since $\kk$ has characteristic zero, $\overline Y$ is smooth. It is projective, and the covering extends to a finite separable morphism
\[
\pi:\overline Y\longrightarrow\PP^1_{\kk}
\]
of degree $q$. Over the punctured line the normalization is exactly $Y$, because $Y$ is already finite and normal with this function field. Thus every ramification point of $\pi$ lies over $0$ or $\infty$.

Let $r_0$ and $r_\infty$ be the numbers of distinct points over $0$ and $\infty$. Both are positive, and all these points are $\kk$-rational. For each of the two fibres, the sum of the ramification indices is $q$. The characteristic-zero Riemann--Hurwitz formula \cite[Tag~0C1B]{Stacks} consequently gives
\begin{align}
2g(\overline Y)-2
&=-2q+\sum_{P\mid0}(e_P-1)+\sum_{P\mid\infty}(e_P-1)\notag\\
&=-2q+(q-r_0)+(q-r_\infty)\notag\\
&=-r_0-r_\infty.\label{eq:kummer-rh}
\end{align}
The left-hand side is at least $-2$, while the right-hand side is at most $-2$. Hence equality holds, and
\[
g(\overline Y)=0,\qquad r_0=r_\infty=1.
\]
Write $P_0$ and $P_\infty$ for the two points above $0$ and $\infty$. Each has ramification index $q$.

A smooth projective genus-zero curve over an algebraically closed field is isomorphic to $\PP^1$; see \cite[Tag~0C6L]{Stacks}. In the present situation, the coordinate can also be obtained directly from Riemann--Roch. The space of rational functions with at most a simple pole at $P_\infty$ and no other pole has dimension two, while its subspace of regular functions has dimension one. Choose a nonconstant function in the former space. It has a simple pole at $P_\infty$, and the resulting map to $\PP^1$ has degree one, so it is an isomorphism. Subtracting its value at $P_0$ gives a coordinate $s$ which vanishes at $P_0$. Its zero is simple, because its pole divisor has degree one. Thus $s$ has a simple zero at $P_0$ and a simple pole at $P_\infty$. The divisors of $\pi^*z$ and $s^q$ are both
\[
q[P_0]-q[P_\infty].
\]
Their quotient therefore has no zero or pole on $\overline Y$. It is a nonzero constant, since regular functions on an integral projective curve are constant. Thus $\pi^*z=c s^q$ for some $c\in\kk^\times$. Choose $b\in\kk^\times$ with $b^q=c$ and put $t=bs$. Then $\pi^*z=t^q$. Removing $P_0$ and $P_\infty$ identifies $Y$ with $\Spec\kk[t,t^{-1}]$ and proves~\eqref{eq:kummer-cover}.
\end{proof}

For later use, write
\begin{equation}\label{eq:kummer-ring-map}
R\longrightarrow R_q=\kk[t,t^{-1}],\qquad z\longmapsto t^q.
\end{equation}
This is a finite free extension of degree $q$. Indeed, every exponent $n\in\mathbb Z$ has a unique expression $n=aq+i$ with $0\le i<q$, so $1,t,\ldots,t^{q-1}$ form an $R$-basis. The extension is \'etale because the derivative $qt^{q-1}$ of $t^q-z$ is a unit in $R_q$. It is also faithfully flat, being free of positive rank.

\subsection{Removing the component group}

\begin{proposition}\label{prop:torsor-section}
Let $G$ be a linear algebraic group over $\kk$, and let $P\to X=\Gm$ be a right torsor under $G_X$. For some integer $q\ge1$, the pullback of $P$ along~\eqref{eq:kummer-ring-map} has a global section.
\end{proposition}

\begin{proof}
\emph{The identity component.}
Every algebraic group over a characteristic-zero field is smooth \cite[Tag~047N]{Stacks}. Its identity component $H=G^\circ$ is a smooth connected normal subgroup, and the quotient $\Pi=G/H$ is a finite \'etale group scheme. Over the algebraically closed field $\kk$, $\Pi$ is constant.

The morphism $P\to X$ is smooth and surjective. These properties can be checked after a faithfully flat trivializing base change, where it becomes $G_X\to X$. A smooth surjective morphism has sections \'etale-locally on its base \cite[Tag~055U]{Stacks}. Each such section trivializes the torsor by~\eqref{eq:comparison-torsor-identity}. Hence $P$ may be treated as an \'etale-locally trivial torsor.

\emph{The finite quotient.}
Form the quotient
\[
Q=P/H_X.
\]
For completeness, it can be constructed by descent from trivializations of $P$. On a trivializing \'etale cover $U\to X$, the quotient is $\Pi\times_{\kk}U$. Transition maps for a right $G$-torsor are left multiplications by elements of $G$. They induce left multiplications on $G/H$, and these satisfy the same cocycle identities. Descent for finite \'etale schemes therefore produces $Q$, finite \'etale over $X$. Since $H$ is normal, the quotient group $\Pi$ acts on the right, making $Q$ a $\Pi_X$-torsor.

The map $P\to Q$ is itself a torsor under the constant group $H_Q$. To verify the group and the action explicitly, restrict~\eqref{eq:comparison-torsor-identity} to pairs with the same image in $Q$. This gives
\begin{equation}\label{eq:kummer-h-torsor-identity}
P\times_{\kk}H\xrightarrow{\ \sim\ }P\times_Q P,
\qquad(p,h)\longmapsto(p,p\cdot h).
\end{equation}
The assertion can be checked on a trivialization of $P$, where it is
\[
G\times_{\kk}H\xrightarrow{\ \sim\ }G\times_{G/H}G.
\]
Its inverse sends $(g,g')$ to $(g,g^{-1}g')$, and $g^{-1}g'\in H$ is exactly the condition that the two right cosets agree. Also, $G\to G/H$ is a faithfully flat $H$-torsor, as is seen by restricting to its cosets. These properties descend to $P\to Q$. Thus the group in~\eqref{eq:kummer-h-torsor-identity} is the base change of the original $H$ over $\kk$.

One can also see this constancy in transition functions after fixing a section of $Q$. If $p_i$ are local sections of $P$ and $p_j=p_i g_{ij}$ on an overlap, represent the chosen quotient section locally by cosets $a_iH$. Such representatives can be chosen after refining the trivializing cover: $\Pi$ is finite constant, and every coset has a $\kk$-point. Equality of the quotient sections says
\[
a_iH=g_{ij}a_jH.
\]
Consequently $h_{ij}=a_i^{-1}g_{ij}a_j$ belongs to $H$, and the corresponding lifts satisfy
\[
p_j a_j=p_i a_i h_{ij}.
\]
These are transition functions for a torsor with the usual right action of $H$. This is precisely the reduction used below, and it shows directly why Theorem~\ref{thm:pianzola} applies to the constant group $H$.

\emph{A connected covering.}
Choose a connected component $Q_0$ of $Q$. Because $Q$ is finite \'etale over the noetherian scheme $X$, its connected components are open and closed. The image of $Q_0$ in $X$ is closed by finiteness and open by \'etaleness. It is nonempty, so connectedness of $X$ implies that the image is all of $X$. Therefore $Q_0\to X$ is a nonempty connected finite \'etale covering, of some degree $q\ge1$.

By Lemma~\ref{lem:kummer}, identify this covering with
\[
X_q=\Spec R_q\longrightarrow X,\qquad z=t^q.
\]
Let $j:X_q\to Q$ be the resulting inclusion of the component. It determines a section of the pulled-back finite quotient,
\[
s:X_q\longrightarrow Q\times_X X_q,\qquad y\longmapsto(j(y),y).
\]
Take its inverse image in $P\times_X X_q$:
\[
T=(P\times_X X_q)\times_{Q\times_X X_q,\,s}X_q.
\]
Equivalently, $T=P\times_{Q,\,j}X_q$. Base change of~\eqref{eq:kummer-h-torsor-identity} gives
\[
T\times_{\kk}H\simeq T\times_{X_q}T.
\]
Since faithful flatness is preserved by base change, $T\to X_q$ is a torsor under $H\times_{\kk}X_q$.

\emph{Trivializing the connected torsor.}
The group $H$ is smooth, connected and linear, and $X_q$ is the punctured affine line. As above, smoothness makes $T$ \'etale-locally trivial. All hypotheses of Theorem~\ref{thm:pianzola} therefore hold, and $T\to X_q$ has a global section. Composing that section with $T\to P\times_X X_q$ gives a global section of the pulled-back original torsor.
\end{proof}

\subsection{Normalization at the evaluation point}

We apply Proposition~\ref{prop:torsor-section} to $\Sigma$. For an object $A\in\Cat$, write $A_q=A\otimes_R R_q$.

\begin{theorem}\label{thm:normalized-comparison}
There exist an integer $q\ge1$ and natural tensor-compatible isomorphisms
\begin{equation}\label{eq:kummer-normalized-comparison}
\gamma_A:A_1\otimes_{\kk}R_q\xrightarrow{\ \sim\ }A_q,
\qquad A\in\Cat,
\end{equation}
whose component on $R$ is the identity and whose specialization at $t=1$ is the identity of $A_1$ for every $A$.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:tannaka} represents the comparisons by the $G_R$-torsor $\Sigma$. Proposition~\ref{prop:torsor-section} gives a global section of $\Sigma\times_R R_q$ for some $q$. Let $\gamma_A^0$ be the resulting family of comparisons. It remains to adjust its value at $t=1$.

The substitution $z=t^q$ sends $t=1$ to $z=1$. Accordingly, there are canonical identifications
\begin{equation}\label{eq:kummer-specialized-modules}
A_q\otimes_{R_q}\kk
\simeq A\otimes_R\kk=A_1,
\qquad
(A_1\otimes_{\kk}R_q)\otimes_{R_q}\kk\simeq A_1.
\end{equation}
Here the $R_q$-module structure on $\kk$ is evaluation at $t=1$. Under these identifications, the specialization of $\gamma_A^0$ is an invertible $\kk$-linear map
\[
a_A:A_1\longrightarrow A_1.
\]
Specializing naturality gives $\phi_1a_A=a_D\phi_1$ for every horizontal $\phi:A\to D$. Specializing tensor compatibility gives $a_{A\otimes D}=a_A\otimes a_D$, and the unit component gives $a_R=\id_{\kk}$. Thus the entire family $a=(a_A)$ is a single element of $G(\kk)=\Aut^\otimes(\omega_1)(\kk)$.

Define
\begin{equation}\label{eq:kummer-normalization-formula}
\gamma_A=\gamma_A^0\circ(a_A^{-1}\otimes_{\kk}1).
\end{equation}
This is the action of the constant element $a^{-1}\in G(\kk)$ on the global section, so it remains a tensor comparison over $R_q$. Explicitly, naturality of $a^{-1}$ gives
\[
(\phi_1\otimes1)(a_A^{-1}\otimes1)
=(a_D^{-1}\otimes1)(\phi_1\otimes1),
\]
which, combined with naturality of $\gamma^0$, proves naturality of $\gamma$. Likewise, $a_{A\otimes D}^{-1}=a_A^{-1}\otimes a_D^{-1}$ proves tensor compatibility, and $a_R^{-1}=\id$ preserves the unit component.

Finally, specialization of~\eqref{eq:kummer-normalization-formula} is $a_Aa_A^{-1}=\id_{A_1}$. This proves the required normalization simultaneously on every object.
\end{proof}

In particular, define
\[
\spmap_{A,1}:A_q\longrightarrow A_1,
\qquad a\otimes p(t)\longmapsto p(1)\overline a.
\]
The conclusion of Theorem~\ref{thm:normalized-comparison} can then be written
\begin{equation}\label{eq:kummer-normalization-on-elements}
\spmap_{A,1}\bigl(\gamma_A(x\otimes1)\bigr)=x
\qquad(x\in A_1).
\end{equation}
The maps $\gamma_A$ are defined over $\kk$, and their coefficients in chosen bases are Laurent polynomials in $t$. Consequently they are global on the punctured line and preserve algebraic Laurent coefficients under analytic realization. Equation~\eqref{eq:kummer-normalization-on-elements} will ensure that the realized lift has the prescribed value at $1$.

\section{Lifting the inverse relation}
\label{sec:lifting}

We return to the modules $M,N$ constructed in
Section~\ref{sec:fibre-relation}. Let $\Cat=\langle M\rangle^\otimes$
be their ambient tensor category. The surjective horizontal map
$\mu:M\otimes_R M\to N$ identifies $N$ with a quotient of an object
of $\Cat$, so $N\in\Cat$. The unit object $R$ also belongs to $\Cat$,
and the horizontal map $\iota:R\to N$ is a morphism of this full
subcategory. Thus one tensor comparison applies simultaneously to
$M$, $M\otimes_R M$, $N$, $R$, and the two maps that encode
equation~\eqref{eq:fibre-inverse-relation}.

Choose $q\geq1$ and a normalized comparison from
Theorem~\ref{thm:normalized-comparison}. Write
\[
 R_q=\kk[t,t^{-1}],\qquad z\longmapsto t^q,
 \qquad A_q=A\otimes_R R_q.
\]
The comparison consists of isomorphisms
\[
 \gamma_A:A_1\otimes_{\kk} R_q\xrightarrow{\ \sim\ }A_q
 \qquad(A\in\Cat).
\]
They are natural for the horizontal morphisms in $\Cat$, compatible
with tensor products, equal to the identity on the unit, and equal to
the identity after specialization at $t=1$.

\subsection{Preservation of the product identity}

Define
\begin{equation}\label{eq:lift-UV}
 U=\gamma_M(\bar f\otimes1),\qquad
 V=\gamma_M(\bar g\otimes1)
 \quad\text{in }M_q.
\end{equation}
Here $\bar f,\bar g$ are the algebraic fibre classes in $M_1$.
They are vectors over $\kk$ even though their numerical evaluations
may be transcendental. Denote the base changes of $\mu$ and $\iota$
by
\[
 \mu_q:M_q\otimes_{R_q}M_q\longrightarrow N_q,
 \qquad\iota_q:R_q\longrightarrow N_q.
\]

Naturality for $\mu$ gives the commutative square
\[
\begin{tikzcd}[column sep=large,row sep=large]
 (M_1\otimes_{\kk} M_1)\otimes_{\kk} R_q
   \arrow[r,"\gamma_{M\otimes_R M}"]
   \arrow[d,"\mu_1\otimes1"']
 & (M\otimes_R M)\otimes_R R_q\arrow[d,"\mu_q"]\\
 N_1\otimes_{\kk} R_q\arrow[r,"\gamma_N"']&N_q.
\end{tikzcd}
\]
In this diagram, the upper right corner is identified with
$M_q\otimes_{R_q}M_q$. Tensor compatibility identifies the upper
horizontal arrow with $\gamma_M\otimes_{R_q}\gamma_M$. Applying
the square to $(\bar f\otimes\bar g)\otimes1$ therefore gives
\begin{align}
 \mu_q(U\otimes V)
 &=\gamma_N\bigl(\mu_1(\bar f\otimes\bar g)\otimes1\bigr)
       \notag\\
 &=\gamma_N\bigl(\iota_1(1)\otimes1\bigr)
       \notag\\
 &=\iota_q\bigl(\gamma_R(1)\bigr)
  =\iota_q(1).
 \label{eq:lift-module-inverse}
\end{align}
The second equality uses~\eqref{eq:fibre-inverse-relation}. The third
is naturality for the morphism $\iota$, and the final equality uses
preservation of the tensor unit. Each equality is in $N_q$. In
particular, this argument does not equip $M_q$ with an algebra
structure or replace the product morphism by an unspecified product.

\subsection{Realization by functions on the covering}

Put
\[
 \mathcal A_t=\mathcal O(\CC)[t^{-1}].
\]
For $A=M,N$, define an $R_q$-linear map
\begin{equation}\label{eq:lift-realization}
 \rho_A:A_q\longrightarrow\mathcal A_t,
 \qquad a(z)\otimes p(t)\longmapsto a(t^q)p(t).
\end{equation}
There are two points to check in this definition. First, the expression
belongs to $\mathcal A_t$. If $a(z)=z^{-b}F(z)$ with $F$ entire and
$b\geq0$, then
\[
 a(t^q)p(t)=t^{-qb}F(t^q)p(t).
\]
The composition $F(t^q)$ is entire, and multiplication by the Laurent
polynomial $t^{-qb}p(t)$ produces at most a pole at $0$. Since every
element of $A$ belongs to $\mathcal A_z$, this proves the assertion.

Second, the formula must respect the balancing relation of the tensor
product. For $r\in R$, $a\in A$, and $p\in R_q$, it gives
\[
 \rho_A((ra)\otimes p)
 =r(t^q)a(t^q)p(t)
 =\rho_A\bigl(a\otimes r(t^q)p(t)\bigr).
\]
Thus the formula is $R$-balanced and induces the asserted map. Its
$R_q$-linearity follows directly by multiplication in the second
factor.

The realization respects the product morphism. For pure tensors
$X=a\otimes p$ and $Y=b\otimes r$, one has
\begin{align*}
 \rho_N\bigl(\mu_q(X\otimes Y)\bigr)
 &=\rho_N(ab\otimes pr)\\
 &=a(t^q)b(t^q)p(t)r(t)\\
 &=\rho_M(X)\rho_M(Y).
\end{align*}
Every tensor is a finite sum of pure tensors, so bilinearity extends
the identity to all $X,Y\in M_q$. Also
$\rho_N(\iota_q(1))=1$. Accordingly, define
\begin{equation}\label{eq:lift-uv}
 u=\rho_M(U),\qquad v=\rho_M(V).
\end{equation}
Applying $\rho_N$ to~\eqref{eq:lift-module-inverse} gives
\begin{equation}\label{eq:lift-functional-inverse}
 u(t)v(t)=1\qquad(t\in\CC^\times).
\end{equation}
No injectivity assertion about $\rho_M$ or $\rho_N$ is needed: the
argument uses only their well-definedness and the displayed compatibility
with multiplication.

\subsection{Preservation of the numerical values}

The specialization map for any object $A\in\Cat$ is
\begin{equation}\label{eq:lift-specialization}
 \spmap_{A,1}:A_q\longrightarrow A_1,
 \qquad a\otimes p\longmapsto p(1)\bar a.
\end{equation}
Indeed, specializing $R_q$ at $t=1$ specializes $R$ at $z=1$, since
$1^q=1$. For $A=M,N$, the numerical evaluation maps from
\eqref{eq:fibre-numerical-evaluation} satisfy
\begin{equation}\label{eq:lift-evaluation-compatibility}
 \rho_A(X)(1)=\ev_{A,1}\bigl(\spmap_{A,1}(X)\bigr)
 \qquad(X\in A_q).
\end{equation}
For $X=a\otimes p$, both sides are $a(1)p(1)$; linearity then proves
the formula for a general element.

The normalized comparison satisfies
\[
 \spmap_{A,1}\bigl(\gamma_A(x\otimes1)\bigr)=x
 \qquad(x\in A_1).
\]
Taking $A=M$ and $x=\bar f,\bar g$, respectively, and using
\eqref{eq:lift-evaluation-compatibility}, gives
\begin{align}
 u(1)&=\ev_{M,1}(\bar f)=f(1)=\xi,
 &v(1)&=\ev_{M,1}(\bar g)=g(1)=\xi^{-1}.
 \label{eq:lift-values}
\end{align}
Thus the normalization controls the actual values without identifying
the algebraic fibre with a subspace of $\CC$.

The construction so far proves the following lifting statement.

\begin{proposition}\label{prop:unit-lift}
Let $f,g\in\Ew$ satisfy $f(1)g(1)=1$, and let $M$ be the module
in~\eqref{eq:fibre-module-M}, with $h$ supplied by
\eqref{eq:fibre-divided-relation}. There exist an integer $q\geq1$ and
elements $U,V\in M_q$ whose realizations $u=\rho_M(U)$ and
$v=\rho_M(V)$ belong to $\mathcal A_t$ and satisfy
\[
 uv=1,\qquad u(1)=f(1),\qquad v(1)=g(1).
\]
If $F_1,\ldots,F_s$ is the finite list of generators used to define
$M$, then there are Laurent polynomials $p_j,r_j\in\kk[t,t^{-1}]$
such that
\begin{equation}\label{eq:lift-explicit-sums}
 u(t)=\sum_{j=1}^s p_j(t)F_j(t^q),\qquad
 v(t)=\sum_{j=1}^s r_j(t)F_j(t^q).
\end{equation}
Every $F_j$ belongs to $\Ew$.
\end{proposition}

To obtain the last assertion, use that the displayed generators of $M$
also generate $M_q$ over $R_q$. Thus $U=\sum_j F_j\otimes p_j$ and
$V=\sum_j F_j\otimes r_j$ for suitable coefficients in $R_q$.
Applying~\eqref{eq:lift-realization} gives
\eqref{eq:lift-explicit-sums}. This reasoning does not require the list
$F_1,\ldots,F_s$ to be a basis.

\subsection{Laurent coefficients and growth}

\begin{proposition}\label{prop:lifted-properties}
The functions $u,v$ in Proposition~\ref{prop:unit-lift} have the following
properties.
\begin{enumerate}
 \item They are holomorphic on $\CC^\times$ and meromorphic at $0$.
 \item Their Laurent expansions at $0$ have coefficients in a common
 number field contained in $\kk$ and only finitely many negative powers.
 \item There are constants $C\geq1$ and $D\geq0$ such that
 \begin{equation}\label{eq:lift-growth}
  |u(t)|,\ |v(t)|
    \leq C(1+|t|)^D\exp(C|t|^{2q})
    \qquad(|t|\geq1).
 \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Write $u,v$ as in~\eqref{eq:lift-explicit-sums}. Each composition
$F_j(t^q)$ is entire. A Laurent polynomial has no finite pole except
possibly at $0$, where its principal part is finite. Finite sums and
products preserve these properties, proving~\textup{(i)} and the
finiteness of the negative powers in~\textup{(ii)}.

Choose a number field $K_j$ containing the normalized Taylor
coefficients of $F_j$, and write
\[
 F_j(z)=\sum_{n\geq0}a_{j,n}\frac{z^n}{n!},
 \qquad a_{j,n}\in K_j.
\]
Then
\[
 F_j(t^q)=\sum_{n\geq0}\frac{a_{j,n}}{n!}t^{qn}.
\]
Choose one finite number field $K$ containing all the finitely many
fields $K_j$ and all coefficients of $p_j,r_j$. Such a field exists
because a compositum of finitely many number fields is finite over
$\QQ$. If $p_j(t)=\sum_{\ell=L_j}^{U_j}p_{j,\ell}t^\ell$, the
coefficient of $t^b$ in $p_j(t)F_j(t^q)$ is
\begin{equation}\label{eq:lift-laurent-coefficient}
 \sum_{\substack{L_j\leq\ell\leq U_j\\
                  b-\ell\in q\mathbb Z_{\geq0}}}
       p_{j,\ell}\frac{a_{j,(b-\ell)/q}}{((b-\ell)/q)!}.
\end{equation}
It is a finite sum in $K$. Summing over the finite index set of $j$
therefore gives Laurent coefficients of $u$ in $K$; the identical
calculation with $r_j$ gives those of $v$. The series converge on
punctured discs because they arise from convergent entire series
multiplied by Laurent polynomials. This proves~\textup{(ii)}.

By Lemma~\ref{lem:entire-growth}, there are constants $C_j>0$ with
\[
 |F_j(t^q)|\leq C_j\exp(|t|^{2q})\qquad(t\in\CC).
\]
Choose a nonnegative integer $D$ at least as large as every positive
exponent appearing in any $p_j$ or $r_j$. For $|t|\geq1$ and an exponent
$\ell\leq D$, one has $|t^\ell|\leq(1+|t|)^D$, also when
$\ell<0$. It follows, for example, that
\[
 |p_j(t)|\leq\left(\sum_{\ell=L_j}^{U_j}|p_{j,\ell}|\right)
             (1+|t|)^D.
\]
The same bound holds for $r_j$ with its own coefficient sum. Multiply
by the estimates for $F_j(t^q)$ and sum over $j$. Increasing a common
constant to be at least $1$ gives~\eqref{eq:lift-growth}, proving
\textup{(iii)}.
\end{proof}

For $q>1$, a function $F_j(t^q)$ need not be an $E$-function in the
variable $t$. Proposition~\ref{prop:lifted-properties} records exactly
the properties that will be used in Section~\ref{sec:classification}:
the possible finite pole is confined to $0$, the Laurent coefficients
are algebraic, and both reciprocal functions satisfy a finite-order
growth bound.

\subsection{The lifting calculation in coordinates}

The following coordinate description makes explicit the compatibility
conditions carried by the tensor comparison. Choose $R$-bases
$e_1,\ldots,e_r$ of $M$ and $n_1,\ldots,n_s$ of $N$. Their elements
are actual functions in $\mathcal A_z$. There are unique structure
coefficients $c_{ij}^{\ell},d_\ell\in R$ such that
\begin{equation}\label{eq:lift-structure-coefficients}
 e_i e_j=\sum_{\ell=1}^s c_{ij}^{\ell}(z)n_\ell,
 \qquad
 1=\sum_{\ell=1}^s d_\ell(z)n_\ell.
\end{equation}
Their specializations at $z=1$ give the coordinate descriptions of
$\mu_1$ and $\iota_1$.

Represent $\gamma_M$ and $\gamma_N$ by the invertible matrices
\[
 \mathsf A(t)\in\GL_r(R_q),\qquad
 \mathsf B(t)\in\GL_s(R_q),
\]
using the column convention
\begin{align*}
 \gamma_M(\bar e_i\otimes1)
   &=\sum_{a=1}^r\mathsf A_{ai}(t)(e_a\otimes1),\\
 \gamma_N(\bar n_m\otimes1)
   &=\sum_{\ell=1}^s\mathsf B_{\ell m}(t)(n_\ell\otimes1).
\end{align*}
The specialization condition reads
\begin{equation}\label{eq:lift-matrix-normalization}
 \mathsf A(1)=I_r,\qquad\mathsf B(1)=I_s.
\end{equation}

Expand both sides of the naturality identity for $\mu$ on
$\bar e_i\otimes\bar e_j$. On one side, tensor compatibility first
applies the two columns of $\mathsf A$, and then multiplication uses
$c_{ab}^{\ell}(t^q)$. On the other side, specialization first gives
$c_{ij}^m(1)$, and then $\gamma_N$ applies $\mathsf B$. Comparing
the coefficients of $n_\ell\otimes1$ gives
\begin{equation}\label{eq:lift-matrix-product}
 \sum_{a,b=1}^r
     \mathsf A_{ai}(t)\mathsf A_{bj}(t)c_{ab}^{\ell}(t^q)
   =\sum_{m=1}^s c_{ij}^{m}(1)\mathsf B_{\ell m}(t)
 \qquad(i,j,\ell).
\end{equation}
Naturality for the unit morphism similarly gives
\begin{equation}\label{eq:lift-matrix-unit}
 \sum_{m=1}^s d_m(1)\mathsf B_{\ell m}(t)=d_\ell(t^q)
 \qquad(1\leq\ell\leq s).
\end{equation}
These are simultaneous constraints on the two comparison matrices.
They are the specific multiplication and unit constraints required by
the proof.

Write
\[
 \bar f=\sum_{i=1}^r x_i\bar e_i,
 \qquad\bar g=\sum_{j=1}^r y_j\bar e_j,
 \qquad x_i,y_j\in\kk.
\]
Equation~\eqref{eq:fibre-inverse-relation} is equivalent to
\begin{equation}\label{eq:lift-matrix-fibre}
 \sum_{i,j=1}^r x_i y_j c_{ij}^{m}(1)=d_m(1)
 \qquad(1\leq m\leq s).
\end{equation}
The coefficient of $n_\ell\otimes1$ in $\mu_q(U\otimes V)$ is
therefore
\begin{align*}
 &\sum_{i,j=1}^r x_i y_j
       \sum_{a,b=1}^r
         \mathsf A_{ai}(t)\mathsf A_{bj}(t)c_{ab}^{\ell}(t^q)\\
 &\quad=\sum_{m=1}^s\mathsf B_{\ell m}(t)
             \sum_{i,j=1}^r x_i y_jc_{ij}^{m}(1)\\
 &\quad=\sum_{m=1}^s\mathsf B_{\ell m}(t)d_m(1)
   =d_\ell(t^q).
\end{align*}
The three equalities use~\eqref{eq:lift-matrix-product},
\eqref{eq:lift-matrix-fibre}, and~\eqref{eq:lift-matrix-unit}, in that
order. By~\eqref{eq:lift-structure-coefficients}, the last expression
is precisely the coefficient of the unit in $N_q$. This recovers
\eqref{eq:lift-module-inverse} coefficient by coefficient.

The corresponding analytic function is
\[
 u(t)=\sum_{a,i=1}^r\mathsf A_{ai}(t)x_i e_a(t^q).
\]
At $t=1$, equation~\eqref{eq:lift-matrix-normalization} yields
\[
 u(1)=\sum_{i=1}^r x_i e_i(1)
      =\ev_{M,1}(\bar f)=f(1).
\]
The coefficients $x_i$ and those of $\mathsf A(t)$ are algebraic;
the values $e_i(1)$ are permitted to be transcendental. This is the
coordinate form of the distinction between algebraic coefficients of
the comparison and numerical values of the functions it compares.

\section{Classification of the lifted functions}\label{sec:classification}

The lifting proposition produces two functions whose product is identically
equal to one.  Proposition~\ref{prop:lifted-properties} gives additional
information of two different kinds: a growth bound on large circles, and
algebraicity of the Laurent coefficients at the origin.  We now show how these
properties determine the form of the functions.  The growth bound forces a
normalized entire logarithm to be a polynomial.  The Laurent expansion then
determines the multiplicative constant and proves that the coefficients of
this polynomial are algebraic.  We give both arguments explicitly.

\begin{lemma}\label{lem:exponential-classification}
Let $u$ and $v$ be holomorphic functions on $\mathbb C^\times$, meromorphic
at the origin, such that
\begin{equation}\label{eq:classification-product}
  u(t)v(t)=1\qquad(t\in\mathbb C^\times).
\end{equation}
Assume that the Laurent coefficients of $u$ at the origin belong to $\kk$.
Suppose, moreover, that there are an integer $d\geq1$ and real constants
$C\geq1$, $D\geq0$ such that
\begin{equation}\label{eq:classification-growth}
  |u(t)|,\ |v(t)|
  \leq C(1+|t|)^D\exp(C|t|^d)
  \qquad(|t|\geq1).
\end{equation}
Then there are uniquely determined elements
\[
  m\in\mathbb Z,\qquad \alpha\in\kk^\times,
  \qquad P\in\kk[t],\qquad P(0)=0,
\]
with $\deg P\leq d$, such that
\begin{equation}\label{eq:classification-form}
  u(t)=\alpha t^m e^{P(t)},\qquad
  v(t)=\alpha^{-1}t^{-m}e^{-P(t)}
  \qquad(t\in\mathbb C^\times).
\end{equation}
The degree condition includes the case $P=0$.
\end{lemma}

The coefficient hypothesis is imposed only on $u$.  Algebraicity of the
Laurent coefficients of $v$ follows from the product identity and will
also appear in the proof.  In contrast, the two growth bounds will be
used separately.  We do not require any growth estimate in a punctured
neighbourhood of zero, since the meromorphicity assumption already
specifies the singularities there.

\begin{proof}

\emph{Removal of the factor at the origin.}
Equation~\eqref{eq:classification-product} implies that neither function
vanishes on $\mathbb C^\times$.  In particular, neither is identically zero.
Since $u$ is meromorphic at the origin, its Laurent expansion has a first
nonzero term.  Write
\[
  u(t)=a_m t^m+a_{m+1}t^{m+1}+\cdots,
  \qquad a_m\neq0,
\]
in a sufficiently small punctured disc, where $m$ is an integer.  Thus
$m=\operatorname{ord}_0(u)$; a negative value of $m$ represents a pole.
The hypothesis on the Laurent coefficients gives $a_m\in\kk^\times$.
Here meromorphicity means that multiplication by a sufficiently large
nonnegative power of $t$ gives a holomorphic function near zero.
The resulting holomorphic function has a finite order of vanishing:
otherwise all of its Taylor coefficients would be zero, and the
function would vanish identically near zero.  The identity theorem
would then force $u$ to vanish on $\mathbb C^\times$, contrary to
\eqref{eq:classification-product}.  This justifies the existence of
the finite integer $m$ in every case, including when zero was
originally a removable singularity.

Let $n=\operatorname{ord}_0(v)$, and let $b_n$ be the first nonzero
Laurent coefficient of $v$.  Multiplying the two convergent Laurent series,
the first nonzero term of their product is
$a_m b_n t^{m+n}$.  Its coefficient is nonzero, so it cannot be cancelled
by terms of higher degree.  Comparing with the constant function one in
\eqref{eq:classification-product} gives
\[
  n=-m,\qquad a_m b_{-m}=1.
\]
Consequently the functions
\begin{equation}\label{eq:classification-WZ}
  W(t)=t^{-m}u(t),\qquad Z(t)=t^m v(t),
\end{equation}
initially defined away from zero, have removable singularities at zero.
Their extensions have values $W(0)=a_m$ and $Z(0)=a_m^{-1}$.

Both extensions are entire, because the original functions have no other
finite singularities.  Their product equals one on $\mathbb C^\times$,
and continuity gives the same identity at zero.  We therefore have
\begin{equation}\label{eq:classification-entire-inverse}
  WZ=1\quad\hbox{on }\mathbb C,
  \qquad W(0)=\alpha:=a_m\in\kk^\times.
\end{equation}
In particular, $W$ is nowhere zero on the whole plane, and its reciprocal
is the entire function $Z$.  The algebraicity of $\alpha$ has already been
established, before any logarithm is introduced.

\emph{Construction of a normalized entire logarithm.}
Since $W$ is entire and nowhere zero, the quotient $W'/W$ is entire.
It has an entire primitive on $\mathbb C$.  More explicitly, define
\begin{equation}\label{eq:classification-logarithm}
  L(t)=\int_0^t \frac{W'(s)}{W(s)}\,ds.
\end{equation}
The integral may be taken along any piecewise smooth path from zero to
$t$.  It is independent of the path: the difference of two such integrals
is the integral of an entire function around a closed curve in the simply
connected plane, and is zero by Cauchy's theorem.  Local differentiation
of the integral gives
\[
  L'(t)=\frac{W'(t)}{W(t)},\qquad L(0)=0.
\]
Thus $L$ is entire.  The product rule now yields
\[
  \frac{d}{dt}\bigl(W(t)e^{-L(t)}\bigr)
  =e^{-L(t)}\bigl(W'(t)-W(t)L'(t)\bigr)=0.
\]
An entire function with zero derivative is constant.  Evaluating at zero
and using~\eqref{eq:classification-entire-inverse}, we obtain
\begin{equation}\label{eq:classification-exponential-log}
  W(t)=\alpha e^{L(t)}\qquad(t\in\mathbb C).
\end{equation}
This construction does not involve a choice of a complex logarithm of
$\alpha$.  The normalization $L(0)=0$ separates the value of $W$ at zero
from the variable part of its exponential representation.

\emph{A bound for the real part of the logarithm.}
Fix $r\geq2$ and let $|t|=r$.  For either sign of $m$,
\[
  |t^{-m}|\leq r^{|m|},\qquad |t^m|\leq r^{|m|}.
\]
Combining~\eqref{eq:classification-growth} and
\eqref{eq:classification-WZ}, and using $1+r\leq2r$, gives
\begin{equation}\label{eq:classification-WZ-growth}
  |W(t)|,\ |Z(t)|
  \leq A r^{D+|m|}\exp(Cr^d),\qquad A:=C2^D\geq1.
\end{equation}
Set
\[
  B(r)=\log A+(D+|m|)\log r+Cr^d.
\]
The first bound in~\eqref{eq:classification-WZ-growth} implies
$\log|W(t)|\leq B(r)$.  Since $Z=1/W$, the second implies
$-\log|W(t)|\leq B(r)$.  Together they yield
\[
  -B(r)\leq\log|W(t)|\leq B(r).
\]
All logarithms in these inequalities are ordinary real logarithms of
positive real numbers.  Taking absolute values in
\eqref{eq:classification-exponential-log} gives
$|W(t)|=|\alpha|e^{\operatorname{Re}L(t)}$, and hence
\[
  \operatorname{Re}L(t)=\log|W(t)|-\log|\alpha|.
\]
It follows that
\[
  |\operatorname{Re}L(t)|
  \leq B(r)+\bigl|\log|\alpha|\bigr|.
\]
Because $d\geq1$, we have $\log r\leq r^d$ and $1\leq r^d$ for
$r\geq2$.  The constants in the last bound can therefore be absorbed
into a single constant $C_1>0$, independent of $r$ and $t$, giving
\begin{equation}\label{eq:classification-real-bound}
  |\operatorname{Re}L(t)|\leq C_1r^d
  \qquad(|t|=r\geq2).
\end{equation}
The estimate on the reciprocal is used precisely here: it supplies the
lower bound for $\log|W|$, and therefore controls both signs of
$\operatorname{Re}L$.

\emph{Vanishing of the high Taylor coefficients.}
Since $L$ is entire and $L(0)=0$, write
\[
  L(t)=\sum_{j=1}^{\infty}c_jt^j.
\]
For each fixed $r>0$, this power series converges absolutely and uniformly
on the circle $|t|=r$.  Indeed, convergence on any larger closed disc
implies uniform convergence on this circle.  We may thus take real parts
and integrate term by term in the identity
\[
  \operatorname{Re}L(re^{i\theta})
  =\frac12\sum_{\ell=1}^{\infty}
    \left(c_\ell r^\ell e^{i\ell\theta}
    +\overline{c_\ell}r^\ell e^{-i\ell\theta}\right).
\]
The asserted interchange can also be checked by uniform remainders.
If $L_N$ is the Taylor polynomial of degree $N$, then
$\sup_{\theta}|L(re^{i\theta})-L_N(re^{i\theta})|$ tends to zero.
The same is true after taking real parts and multiplying by
$e^{-ij\theta}$, whose modulus is one.  The difference between the
corresponding integrals has modulus at most $2\pi$ times this supremum,
and hence tends to zero.  Thus the computation with finite sums
passes to the full series without any additional convergence assumption.
For a fixed integer $j\geq1$, multiply by $e^{-ij\theta}$ and integrate
over $0\leq\theta\leq2\pi$.  In the first part of the sum the integral
of $e^{i(\ell-j)\theta}$ is zero unless $\ell=j$, when it equals
$2\pi$.  In the second part every frequency is $-(\ell+j)\neq0$, so
every integral is zero.  Consequently
\begin{equation}\label{eq:classification-Fourier}
  c_jr^j=\frac1\pi\int_0^{2\pi}
    \operatorname{Re}L(re^{i\theta})e^{-ij\theta}\,d\theta.
\end{equation}
In particular, the real part controls each complex Taylor coefficient;
no separate bound for the imaginary part is needed.

For $r\geq2$, equations~\eqref{eq:classification-real-bound} and
\eqref{eq:classification-Fourier} give
\[
  |c_j|r^j
  \leq\frac1\pi\int_0^{2\pi}C_1r^d\,d\theta
  =2C_1r^d,
  \qquad |c_j|\leq2C_1r^{d-j}.
\]
If $j>d$, the right-hand side tends to zero as $r\to\infty$.
The coefficient $c_j$ is independent of $r$, so $c_j=0$.
This holds separately for every integer $j>d$.  We have proved
\begin{equation}\label{eq:classification-polynomial}
  L(t)=P(t):=\sum_{j=1}^{d}c_jt^j\in\mathbb C[t],
  \qquad P(0)=0.
\end{equation}
The possibility that some or all of these coefficients vanish is included.

\emph{Algebraicity of the polynomial.}
It remains to locate the coefficients of $P$ in $\kk$.  Multiplication
of the Laurent series of $u$ by $t^{-m}$ gives the Taylor expansion
\[
  W(t)=\sum_{n=0}^{\infty}w_nt^n,
  \qquad w_n\in\kk,\qquad w_0=\alpha\neq0.
\]
We first check directly that the Taylor coefficients of $Z=1/W$ also
belong to $\kk$.  Write $Z(t)=\sum_{n\geq0}b_nt^n$ near zero.
The constant coefficient of $WZ=1$ gives $b_0=w_0^{-1}$, and comparison
of the coefficient of $t^n$ for $n\geq1$ gives
\[
  w_0b_n+\sum_{j=1}^{n}w_jb_{n-j}=0.
\]
Equivalently,
\begin{equation}\label{eq:classification-inverse-recursion}
  b_0=w_0^{-1},\qquad
  b_n=-w_0^{-1}\sum_{j=1}^{n}w_jb_{n-j}\quad(n\geq1).
\end{equation}
Induction on $n$ proves $b_n\in\kk$ for every $n$: each new
coefficient is obtained from earlier coefficients and the $w_j$ by
field operations in $\kk$.  This also proves directly that the formal
inverse of $W$ lies in $\kk[[t]]$.  Its coefficients agree with those
of the analytic reciprocal, because both satisfy the same recursion.

Differentiation and multiplication of these Taylor series now give
\[
  \frac{W'}{W}=W'Z\in\kk[[t]].
\]
For example, the coefficient of $t^n$ in this series is the finite sum
\[
  \sum_{j=0}^{n}(j+1)w_{j+1}b_{n-j},
\]
which belongs to $\kk$.  On the other hand,
\eqref{eq:classification-logarithm} and
\eqref{eq:classification-polynomial} imply the analytic identity
$W'/W=P'$.  Equality of analytic functions near zero gives equality
of their Taylor coefficients.  Thus, for $1\leq j\leq d$, the
coefficient $jc_j$ of $t^{j-1}$ in $P'$ belongs to $\kk$.
As $\kk$ has characteristic zero, division by the nonzero integer $j$
shows that $c_j\in\kk$.  Since $P(0)=0$, this accounts for every
coefficient, and proves $P\in\kk[t]$.

More explicitly, comparison of the coefficient of $t^{j-1}$ gives
\begin{equation}\label{eq:classification-coefficient-recovery}
  c_j=\frac1j\sum_{\ell=0}^{j-1}
         (\ell+1)w_{\ell+1}b_{j-1-\ell}
  \qquad(1\leq j\leq d).
\end{equation}
Together with~\eqref{eq:classification-inverse-recursion}, this formula
recovers $c_j$ using only $w_0,\ldots,w_j$.  For instance, the first
two coefficients, when present, are
\[
  c_1=\frac{w_1}{\alpha},\qquad
  c_2=\frac{w_2}{\alpha}-\frac{w_1^2}{2\alpha^2}.
\]
These identities make the arithmetic conclusion independent of any
choice of a logarithm of an algebraic number.  They also show that,
once the degree bound is known, only finitely many Taylor coefficients
are needed to recover the entire polynomial $P$.  The preceding
analytic argument is what proves that no further coefficients of $P$
can occur.

The condition on the constant term is essential to this last conclusion.
The logarithmic derivative determines the nonconstant coefficients of
$P$, while the value at zero determines the prefactor $\alpha$.
Our normalization assigns the entire constant factor to $\alpha$;
there is no additional constant in the exponent to determine.

Combining~\eqref{eq:classification-WZ},
\eqref{eq:classification-exponential-log}, and
\eqref{eq:classification-polynomial} proves the formula for $u$ in
\eqref{eq:classification-form}.  The formula for $v$ follows from
$uv=1$.

\emph{Uniqueness.}
In any representation of the asserted form, $e^{P(t)}$ is holomorphic
and nonzero at zero, with value one.  The order of $u$ at zero is
therefore $m$, and its first nonzero Laurent coefficient is $\alpha$.
Both are determined by $u$.  If two normalized polynomials $P$ and
$Q$ give the same remaining exponential factor, then $e^{P-Q}=1$.
Differentiation gives $(P'-Q')e^{P-Q}=0$, hence $P'=Q'$.
Their difference is constant, and $P(0)=Q(0)=0$ makes that constant
zero.  Thus $P=Q$, completing the proof.
\end{proof}

For the functions constructed in Proposition~\ref{prop:unit-lift},
Proposition~\ref{prop:lifted-properties} supplies the hypotheses of
Lemma~\ref{lem:exponential-classification} with $d=2q$.
The resulting representation can be evaluated directly at $t=1$:
\begin{equation}\label{eq:classification-value}
  u(1)=\alpha e^{P(1)}\in\kk^\times\exp(\kk).
\end{equation}
Here $1^m=1$ for every integer $m$, including negative integers, and
$P(1)\in\kk$ because $P$ has finitely many coefficients in $\kk$.
Thus the pullback variable causes no difficulty in recovering the
prescribed value.  Neither a descent of $u$ to the original variable
nor an E-function property for $u$ is needed in this step.

\section{Proof of the unit classification}
\label{sec:main-proof}

We now combine the preceding statements. We prove the inclusion supplied
by exponential functions directly, so that both directions use the
definition of the same ring of values.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\alpha\in\kk^\times$ and $\beta\in\kk$. Consider
\[
 F(z)=\alpha e^{\beta z},\qquad
 G(z)=\alpha^{-1}e^{-\beta z}.
\]
They satisfy $F'=\beta F$ and $G'=-\beta G$, so both are
differentially finite. Their normalized coefficient sequences are
\[
 a_n=\alpha\beta^n,\qquad
 b_n=\alpha^{-1}(-\beta)^n,
\]
and lie in the number field $K=\QQ(\alpha,\beta)$. This also covers
$\beta=0$, with the usual constant coefficient at $n=0$ and zero
coefficients for $n>0$.

There is a constant $A\geq1$ bounding the absolute values of every
conjugate of $\alpha$, $\alpha^{-1}$, and $\beta$. It follows that
\[
 |\sigma(a_n)|,\ |\sigma(b_n)|\leq A^{n+1}
 \qquad(\sigma:K\hookrightarrow\CC).
\]
Choose positive integers $s_+,s_-,s_\beta$ such that
$s_+\alpha$, $s_-\alpha^{-1}$, and $s_\beta\beta$ are algebraic
integers. For $0\leq j\leq n$,
\[
 (s_+s_\beta^n)\alpha\beta^j
   =(s_+\alpha)s_\beta^{n-j}(s_\beta\beta)^j
\]
is integral. Thus $s_+s_\beta^n$ clears $a_0,\ldots,a_n$.
Similarly, $s_-s_\beta^n$ clears $b_0,\ldots,b_n$, because the
factor $(-1)^j$ is integral. These common denominators are
exponentially bounded. Lemma~\ref{lem:absorption} turns each
exponential bound into a bound by a constant times $(n!)^\varepsilon$
for every $\varepsilon>0$. Hence $F,G\in\Ew$. Since
\[
 F(1)=\alpha e^\beta,\qquad
 G(1)=\alpha^{-1}e^{-\beta},\qquad F(1)G(1)=1,
\]
we have proved
\begin{equation}\label{eq:main-easy-inclusion}
 \kk^\times\exp(\kk)\subseteq\valE^\times.
\end{equation}

Conversely, let $\xi\in\valE^\times$, and choose $f,g\in\Ew$
with $f(1)=\xi$ and $g(1)=\xi^{-1}$. Theorem~\ref{thm:division}
gives $h\in\Ew$ satisfying $fg-1=(z-1)h$. Proposition~\ref{prop:laurent-equation}
then permits the construction of the finite differential modules $M,N$
in Section~\ref{sec:fibre-relation}. Their fibres satisfy
$\mu_1(\bar f\otimes\bar g)=\iota_1(1)$.

The results of Sections~\ref{sec:modules}--\ref{sec:kummer} produce a
global tensor comparison over $R_q=\kk[t,t^{-1}]$, for some integer
$q\geq1$, normalized at $t=1$. Proposition~\ref{prop:unit-lift}
applies this comparison to the fibre relation and produces $u,v$ with
\[
 uv=1\quad\text{on }\CC^\times,
 \qquad u(1)=\xi,\qquad v(1)=\xi^{-1}.
\]
By Proposition~\ref{prop:lifted-properties}, both functions are
holomorphic on $\CC^\times$ and meromorphic at $0$, their Laurent
coefficients are algebraic, and they satisfy~\eqref{eq:lift-growth}.
All hypotheses of Lemma~\ref{lem:exponential-classification} therefore
hold with $d=2q$. It follows that
\[
 u(t)=\alpha t^m e^{P(t)}
\]
for some $\alpha\in\kk^\times$, $m\in\ZZ$, and $P\in\kk[t]$
with $P(0)=0$.

Evaluating at $t=1$, and using $1^m=1$, gives
\begin{equation}\label{eq:main-hard-inclusion}
 \xi=u(1)=\alpha e^{P(1)}\in\kk^\times\exp(\kk),
\end{equation}
because $P(1)$ is a finite sum of algebraic numbers. Since $\xi$ was
an arbitrary unit,~\eqref{eq:main-hard-inclusion} proves the reverse
inclusion. Together with~\eqref{eq:main-easy-inclusion}, this proves
the theorem.
\end{proof}

\begin{corollary}\label{cor:strict-class}
Let $\mathbf E_{\mathrm{str}}$ be the ring of values at algebraic
points of $E$-functions in the strict sense. Then
\[
 \mathbf E_{\mathrm{str}}^\times=\kk^\times\exp(\kk).
\]
\end{corollary}

\begin{proof}
Every strict $E$-function belongs to $\Ew$ by
Lemma~\ref{lem:absorption}. If $\xi$ is a unit of
$\mathbf E_{\mathrm{str}}$, both $\xi$ and its reciprocal belong to
$\valE$, so $\xi\in\valE^\times$. Theorem~\ref{thm:main} therefore
gives $\xi\in\kk^\times\exp(\kk)$. Conversely, the functions
$\alpha e^{\beta z}$ and $\alpha^{-1}e^{-\beta z}$ used above
already satisfy exponential bounds for their conjugates and common
denominators. They are strict $E$-functions and their values are
mutual inverses. This proves the other inclusion.
\end{proof}

\end{document}